\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=25mm,includeheadfoot]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Skander Jeddi},pdftitle={Determinantal Divisors of Permutation Contractions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\FF}{\mathbb F}

\newcommand{\one}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\cont}{\operatorname{cont}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\adj}{\operatorname{adj}}

\numberwithin{equation}{section}
\title{Determinantal Divisors of Permutation Contractions}
\author{Skander Jeddi}
\date{31 December 2026}
\thanks{\raggedright Version 2. Substantial AI assistance; not independently human-peer-reviewed. Version 1: \href{https://doi.org/10.5281/zenodo.25833702}{doi:10.5281/zenodo.25833702}.}
\subjclass[2020]{15A15, 15A36, 11C20, 20C30, 68W30}
\keywords{determinantal divisor, balanced pencil, even permutations, valuation domain, Weyl group, integer certificate}
\begin{document}
\begin{abstract}
Let \(A,B\) be compatible integer matrices. We study the collective determinantal divisors generated by the \(k\)-minors of \(APB\) as \(P\) ranges over all, or only even, permutation matrices. The Balanced Pencil Principle identifies the symmetric collective ideals with coefficient ideals of a generic balanced matrix pencil, and the square-output formula computes them via saturated lattices and one scalar correction. We extend the pencil result to all valuation domains, to exact ideal equality over Pr\"ufer domains, and to equality of integral closures over arbitrary integral domains. For any minor order over a valued field, an odd symmetric valuation minimizer has a single-transposition neighbor attaining the even minimum. Single swaps and anchored products of two swaps also certify symmetric global valuation optimality. These local statements yield deterministic factor-free polynomial-bit algorithms and actual original-minor B\'ezout certificates for both groups. We prove equality outside the central band of minor orders, sharp adjacent-order prime-power bounds, and a one-reflection analogue for irreducible crystallographic Weyl groups with unit root half-norms, including every simply-laced type at all primes. A reducible counterexample shows the limit of that analogue. A partition-intersection determinant formula illustrates the balanced pencil. The maximum-rank method over fields is credited in relation to earlier coordinate-transposition results on complementary codes.
\end{abstract}
\maketitle

\section{Introduction}

Given two fixed integral matrices with the same intermediate dimension, permuting the intermediate coordinates changes their contraction without changing either individual matrix's determinantal divisors. We ask which universal divisibility remains:
\[
 \mathcal{G}(A,B)=\gcd_{P\in\mathcal{P}_N}\det(APB),
\]
where \(\mathcal{P}_N\) denotes the set of all \(N\times N\) permutation matrices. Gcds are nonnegative, with gcd zero if every member is zero. One could enumerate the \(N!\) contractions, but we seek an exact formula using only the two input lattices. It may be arithmetically important to compute the gcd rather than merely determine whether some contraction is nonsingular over \(\Q\) or \(\FF_p\); the latter questions discard the higher prime-power information.

This is related to classical determinantal-divisor theory originating with Smith \cite{smith}, and to integer linear algebra algorithms such as Kannan--Bachem \cite{kb}. In those problems a fixed matrix is transformed by arbitrary unimodular operations; here the intermediate permutation is the only allowed variation. Moreover, even when the collective divisor is one there need not be a contraction with determinant \(\pm1\), so the problem is different from unimodular completion of a prescribed submatrix, as studied for example by Zhan \cite{zhan}. There is also a representation-theoretic interpretation:
\[
 \det(APB)=(\bigwedge\nolimits^r A)\,
             (\bigwedge\nolimits^r P)\,
             (\bigwedge\nolimits^r B).
\]
Thus we compute the content of a special symmetric-group matrix coefficient, whose two exterior factors are decomposable. The exterior powers of the standard representation are the classical hook representations (see Peel \cite{peel} for modular hook theory). Our proof does not require simplicity of these modules, semisimplicity, or division by an integer involving \(N!\). We make no priority assertion about this problem; the present objective is a precise and self-contained arithmetic theory including its constructive consequences.

\paragraph{Relation to previous work and this revision.} Version~1 appeared on Zenodo on 31 December 2026 \cite{vone}. The field-rank and rank-increasing-transposition results overlap substantially with Liu's complementary-code theorem \cite{liu}, published before Version~1, which resolves the Nikseresht--Namazi--Beygi Khormaei LCED conjecture \cite{lced} and gives a shortest-swap result. In the equal-output-rank case, the full-rank criterion is precisely the complementary-subspace criterion after taking the kernel of one factor and image of the other; unequal ranks follow by selecting subspaces of the larger one. We give the field argument for self-containedness, not as a new resolution. Liu's Theorem~3 and Lemmas~4--5 give the complementary-pair criterion and the shortest transposition count. The preceding work of Principia Math In Progress \cite{principia} proves the row- or column-sum characterization of singular translates \(M+P\) over every field, using a related rank-one update and difference-root argument (Lemmas~1--2). Its problem is the affine translate rather than the collective arithmetic of a contraction, and its own discussion leaves the LCED conjecture out. We have inspected both these sources. The triangular reflection-product representation used in the new proofs is classical compact-WY linear algebra \cite{wy,compactwy}. We use it for integral compression and odd-word determinant vanishing, rather than claim the representation itself as new. Fixed-order minor optimization also has established links to valuated bimatroids, in particular Murota's algorithms \cite{murota}; we do not claim first discovery of fixed-matrix exchange optimality. Our elementary Schur-complement argument here is used to construct original-minor witnesses for the factor-free collective gcd algorithm.

The principal contributions considered here are the exact arithmetic divisors and coefficient ideals, their valuation-domain extension, the local valuation certificates, the even-permutation reduction at every prime and every minor degree, and their algorithmic consequences. Prior-art searches did not locate these precise joint arithmetic assertions; this is not a completeness or priority claim. The proofs below stand independently of that assessment.

The main result is stated in Section~\ref{sec:main}. The mechanism is a rank-one change under a transposition, combined with an integral corank-one pivot. A simple connectedness argument then detects the obstruction depths. Section~\ref{sec:rectangular} gives the one-sided rectangular case. Section~\ref{sec:algorithm} constructs a polynomial-size certificate without prime factorization. Section~\ref{sec:frontier} extends the computation and actual original-minor certificates to arbitrary rectangular sizes, ranks, and minor degrees. Section~\ref{sec:balanced} identifies the collective sequence with the coefficient ideals of a single balanced pencil and proves Smith divisibility. Section~\ref{sec:ranklocus} gives the arbitrary-field rank theorem, the universal radical identity, and the PID extension. Sections~\ref{sec:localparity}--\ref{sec:localgcd} develop the alternating principle and local gcd descent. Section~\ref{sec:valdomain} treats valuation rings and ideal closure, Section~\ref{sec:applications} illustrates the arithmetic, Section~\ref{sec:weyl} proves the reflection analogue, and Section~\ref{sec:depth} gives sharp bounds away from central orders.

\section{Lattice invariants and the square theorem}\label{sec:main}

A rank-\(r\) row lattice in \(\Z^N\) is \emph{primitive} if it equals its rational span intersected with \(\Z^N\); equivalently its maximal-minor gcd is one. The analogous terminology applies to a column lattice. Write \(\one=(1,\ldots,1)^t\in\Z^N\). For any finite integer vector \(x\), \(\cont(x)\) is its coordinate gcd, zero for the zero vector (including an empty vector). For an element in a free abelian group, its content is the gcd of its coordinates in any integral basis, independent of that basis.

Suppose first that \(A\in\Z^{r\times N}\), \(B\in\Z^{N\times r}\) each has rational rank \(r\). Let \(a,b\) be their respective maximal-minor gcds. Take saturated bases and write
\[
 A=U A_0,\qquad B=B_0 V,\qquad
 A_0\in\Z^{r\times N},\quad B_0\in\Z^{N\times r},
\]
where \(U,V\in\Z^{r\times r}\) are nonsingular, and \(A_0,B_0\) have primitive row and column lattices respectively. Existence follows from Smith normal form, as does \(|\det U|=a,\ |\det V|=b\). In particular \(\mathcal{G}(A,B)=ab\,\mathcal{G}(A_0,B_0)\), so the remaining invariants below are defined on saturated bases.

For primitive \(A_0,B_0\) let
\begin{align*}
 \delta_A&=\cont\bigl([\one^t]\in\Z^{1\times N}/\row_\Z A_0\bigr),&
 s_A&=\cont(A_0\one),\\
 \delta_B&=\cont\bigl([\one]\in\Z^{N\times1}/\col_\Z B_0\bigr),&
 s_B&=\cont(\one^t B_0),\\
 u&=\gcd(\delta_A,s_B),&v&=\gcd(\delta_B,s_A).
\end{align*}
The quotient groups are free, so the first two contents are well-defined even when \(r=N\). If a positive integer \(m\) divides \(\delta_A\), the class of \(\one^t\) is divisible by \(m\) in the quotient. Equivalently there is an integral row \(\ell\) such that \(\ell A_0\equiv\one^t\pmod m\); the same characterization holds for \(\delta_B\). If \(\delta_A=0\), the ones row belongs to the saturated row lattice exactly.

\begin{theorem}[Permutation Contraction Divisor Theorem]\label{thm:square}
For arbitrary \(A\in\Z^{r\times N}, B\in\Z^{N\times r}\), \(1\le r\le N\), the following rules compute \(\mathcal{G}(A,B)\).
\begin{enumerate}
\item If either matrix has rational rank less than \(r\), then \(\mathcal{G}(A,B)=0\).
\item Otherwise use the saturated bases above. If \(uv=0\), then \(\mathcal{G}(A,B)=0\).
\item If \(u,v>0\), choose any integral row \(\ell\in\Z^{1\times r}\), column \(q\in\Z^{r\times1}\) with
\[
 \ell A_0\equiv\one^t\pmod u,\qquad
 B_0q\equiv \one\pmod v.
\]
Then
\begin{equation}\label{eq:formula}
 \boxed{\mathcal{G}(A,B)=ab\gcd\bigl(uv,\ell A_0B_0q\bigr).}
\end{equation}
All choices give the same answer.
\end{enumerate}
\end{theorem}

The mod-one congruence is vacuous. In particular at primes dividing neither of \(u,v\) the primitive orbit divisor is a unit. At a prime dividing exactly one of them the local divisor has that one-sided depth. It is at common primes that the scalar may lower the sum of depths. The quotient contents, saturation multipliers, linear congruence solutions and scalar evaluation are computable in polynomial bit complexity by integer linear algebra with Smith and Hermite multiplier matrices \cite{kb}. No maximal-minor enumeration is needed in this use of saturation.

\section{Transpositions and local necessity}

We prove Theorem~\ref{thm:square} after the primitive reduction, dropping the subscript from \(A_0,B_0\). For rank statements the coefficient field may be arbitrary. In a contraction \(M=APB\), write \(a_i\) for the columns of \(A\) and \(b_i\) for the rows of \(PB\) in their assigned order, so \(M=\sum_i a_i b_i\). Exchanging two assignments \(i,j\) adds
\begin{equation}\label{eq:swap}
 M'-M=(a_i-a_j)(b_j-b_i).
\end{equation}

\begin{lemma}[Two nonconstant partitions]\label{lem:partition}
Given two partitions of the same finite index set, neither consisting of a single part, some pair of indices lies in distinct parts of both partitions.
\end{lemma}
\begin{proof}
Choose two indices separated by the first partition. If they are together in the second, select an index outside that second part. It cannot be in both first parts, and the required pair results.
\end{proof}

\begin{lemma}[Rank-increasing transpositions]\label{lem:rank}
Let \(A\) have full row rank \(r\) over a field. If the span of the row differences of \(B\) has dimension at least \(r-1\), with \(B\) of compatible size (possibly rectangular), then a permutation achieving rank at least \(r-1\) exists. From any initial permutation, scanning transpositions and making only rank-increasing swaps achieves such a rank in at most \(r-1\) successful swaps.
\end{lemma}
\begin{proof}
If \(\rank M=k\) and the two differences in \eqref{eq:swap} lie outside \(\col M\) and \(\row M\), respectively, the new matrix has rank \(k+1\). Indeed transform \(M\) to a pivot form with an identity \(k\times k\) block and zeros elsewhere. In that chart a complementary nonzero coordinate of each difference gives a \((k+1)\)-minor of \(M'\) equal to the product of those coordinates, by multilinearity of the determinant in the rank-one perturbation. Rank cannot grow by more than one.

Suppose \(k<r-1\). Partition the indices by the images of their \(b_i\) in the row quotient by \(\row M\). There are at least two classes because their differences span a space of dimension at least \(r-1>k\). If no swap increases rank, every pair across distinct classes has equal \(a_i\) images modulo \(\col M\). Such pairs form a connected complete multipartite graph, so all these \(a_i\) images coincide. But the \(a_i\) span the \(r\)-dimensional column space, and their images span the quotient of dimension \(r-k\ge2\). This contradiction proves the assertion and gives the scan algorithm.
\end{proof}

For the primitive square case \(B\) has full column rank over every residue field. Its row differences span dimension at least \(r-1\) there, because adjoining any one row to the difference space spans all \(r\) coordinates.

Fix a prime \(p\); we use the local ring \(R=\Z_{(p)}\) and write \(\nu=\nu_p\) with \(\nu(0)=+\infty\). Divisibility modulo \(p^k\) refers to ideals in \(R\). Since the ones-class quotient is free, the largest depth at which the ones vector lies in the row or column lattice modulo a power of \(p\) is \(\nu(\delta_A)\) or \(\nu(\delta_B)\), respectively. The one-sided depths are therefore \(h=\nu(u)\) and \(j=\nu(v)\).

\begin{proposition}[Local obstruction from a star of swaps]\label{prop:necessary}
Suppose \(M=APB\) has rank \(r-1\) modulo \(p\), and \(\det M\) and every determinant of its single-transposition neighbors are divisible by \(p^k\), for \(k\ge1\). Then \(k\le h+j\) (where the right side may be infinite).
\end{proposition}
\begin{proof}
A unit \((r-1)\)-minor permits elimination over \(R\) to \(\operatorname{diag}(I_{r-1},d)\), where \(p^k\mid d\); this includes \(r=1\) using an empty identity block. Consequently modulo \(p^k\) the adjugate of \(M\) is a unit times \(w\ell'\) with primitive column \(w\) and primitive row \(\ell'\), satisfying
\[
 Mw=0,\qquad \ell'M=0\pmod {p^k}.
\]
This follows directly by applying the invertible row and column transformations to the adjugate of the diagonal pivot form. For a column \(c_0\) and a row \(b_0\), the rank-one determinant identity
\(\det(M+c_0b_0)=\det M+b_0\adj(M)c_0\)
holds even if \(M\) is singular, by multilinearity (terms containing two columns from the rank-one perturbation vanish). By \eqref{eq:swap} and the divisibility hypotheses this gives
\[
 (\alpha_i-\alpha_{i'})(\beta_{i'}-\beta_i)\equiv0\pmod {p^k}
 \quad(1\le i<i'\le N),\qquad
 \alpha_i=\ell'a_i,\quad\beta_i=b_iw.
\]
Let \(c,d'\) be the minima of the valuations of the respective differences, each truncated at \(k\) (minimum over an empty set is \(+\infty\) before truncation). If one reaches \(k\), then \(c+d'\ge k\). Otherwise subtract fixed basepoint values, divide their differences by \(p^c,p^{d'}\), and reduce modulo \(p\), producing two nonconstant residue partitions. Lemma~\ref{lem:partition} supplies a pair realizing both minima. Its product forces \(c+d'\ge k\).

If \(c>0\), all the \(\alpha_i\) are constant modulo \(p^c\), with common value a unit: otherwise \(\ell'\) modulo \(p\) would be a nonzero left annihilator of \(A\), contradicting full row rank modulo \(p\). Rescale by this unit to get the ones row in the lattice of \(A\) modulo \(p^c\). Further \(\ell'M=\sum_i\alpha_i b_i\equiv0\pmod {p^k}\), so \(\sum_i b_i\) is divisible by \(p^c\). Hence \(c\le\min(\nu(\delta_A),\nu(s_B))=h\). If \(c=0\) the inequality is automatic. In the same way, using the right kernel and full column rank of \(B\), \(d'\le j\). This proves \(k\le h+j\).
\end{proof}

\begin{corollary}\label{cor:upper}
When \(u,v>0\),
\[
 \min_{P\in\mathcal{P}_N}\nu(\det(APB))\le h+j.
\]
\end{corollary}
\begin{proof}
If every determinant were divisible by \(p^{h+j+1}\), none would have rank \(r\) modulo \(p\). Lemma~\ref{lem:rank} provides a contraction of rank \(r-1\), to which Proposition~\ref{prop:necessary} applies with \(k=h+j+1\), a contradiction. This also excludes the possibility of an entirely singular orbit when \(u,v>0\).
\end{proof}

\section{The scalar correction and exactness}

If \(u=0\), then \(\delta_A=s_B=0\). There is an integral nonzero row \(\ell\) with \(\ell A=\one^t\), and \(\one^tB=0\), so \(\ell APB=0\) for every permutation. Similarly \(v=0\) gives a nonzero right annihilator of every contraction. Hence case 2 of Theorem~\ref{thm:square} holds.

Assume now \(u,v>0\), and choose \(\ell,q\) as in the theorem. All permutations preserve the ones vector. Thus
\[
 \ell APB\equiv0\pmod {p^h},\qquad APBq\equiv0\pmod {p^j}.
\]
For \(h>0\), the row \(\ell\) is primitive locally, since \(\ell A\equiv\one^t\pmod p\). For \(j>0\), the same holds for \(q\). If \(h=0\) or \(j=0\), the nonzero-depth vector, when present, may be completed to an invertible local row or column coordinate system. Factoring its common coordinate divisor shows that every determinant is divisible by \(p^{h+j}\). The scalar \(\ell ABq\) is also divisible by this power. Corollary~\ref{cor:upper} gives precisely that valuation (including \(h=j=0\)).

For \(h,j>0\) complete both \(\ell,q\) to invertible row and column coordinates with them as first row and column. The transformed contraction has its first row divisible by \(p^h\), its first column by \(p^j\), and overlap scalar \(\ell APBq\). Write
\[
 \ell A=\one^t+p^h x,\qquad Bq=\one+p^j y.
\]
Expanding the overlap gives
\[
 \ell APBq=N+p^h x\one+p^j\one^t y+p^{h+j}xPy
       \equiv \ell ABq\pmod {p^{h+j}}.
\]
In each determinant, all terms not using the overlap are divisible by \(p^{h+j}\), because they use separate entries of the special row and column. Thus every determinant has valuation at least
\[
 k_0=\min\{h+j,\nu(\ell ABq)\}.
\]
If \(k_0=h+j\), Corollary~\ref{cor:upper} establishes equality. Otherwise choose a permutation with rank at least \(r-1\) modulo \(p\) by Lemma~\ref{lem:rank}. The first row and first column of its transformed matrix vanish modulo \(p\). Hence its complementary \((r-1)\)-minor is a unit. In expansion, the overlap times that unit minor has valuation \(k_0<h+j\) and the other terms have valuation at least \(h+j\). This attains \(k_0\). We have proved at every prime
\begin{equation}\label{eq:local}
 \min_P\nu_p(\det(APB))=\min\{h+j,\nu_p(\ell ABq)\}.
\end{equation}
All the quantities on the right are finite after taking the minimum, so the primitive divisor is a positive integer. Its local valuations are exactly those of \(\gcd(uv,\ell ABq)\). Reintroducing the saturation factors proves Theorem~\ref{thm:square}.

For completeness the scalar residue is itself independent of the choices when reduced modulo \(uv\). If \(\ell'\) is another allowed row, then \((\ell-\ell')A\equiv0\pmod u\), and \(A\) primitive with a unimodular completion implies \(\ell-\ell'\equiv0\pmod u\). Also \(ABq\equiv0\pmod v\). Their pairing is thus divisible by \(uv\). Changing the allowed column is symmetric. The quotient contents themselves are intrinsic, and formula \eqref{eq:formula} applies to any saturated bases.

\begin{corollary}[Rational maximum rank]\label{cor:rank}
If \(A,B\) have rational rank \(r\) in the square-output setting, the maximum rank of \(APB\) over all permutations is either \(r\) or \(r-1\). It is \(r-1\) precisely when, in the primitive reduction, \(u=0\) or \(v=0\).
\end{corollary}
\begin{proof}
Lemma~\ref{lem:rank} over \(\Q\) gives the lower bound. Theorem~\ref{thm:square} characterizes the completely singular orbit.
\end{proof}

\subsection{Examples of the two-sided correction and nonattainment}

\begin{example}[Overlap strictly reduces the sum of depths]
Take \(N=3,r=2\), with
\[
 A=\begin{pmatrix}1&1&1\\1&-1&0\end{pmatrix},\qquad B=A^t.
\]
Both lattices are primitive (there is a unit maximal minor). The ones vector belongs exactly to both, so \(\delta_A=\delta_B=0\), \(s_A=s_B=3\), and \(u=v=3\). Take \(\ell=(1,0)\), \(q=(1,0)^t\). The overlap is 3, not 9, so \(\mathcal{G}=3\). Indeed each contraction is diagonal with first entry 3 and remaining entry the inner product of \((1,-1,0)\) with a permutation of itself, whose possible values include \(1,-1,2,-2\). The same effect occurs for the prime two using \(N=4\) and extending the second row by a zero: \(u=v=4\), overlap 4.
\end{example}

\begin{example}[The sum of depths can also be attained]
For \(r=1\), \(A=(1,1,1,3)\), \(B=A^t\), the primitive quotient ones-class contents are both 2 (equivalently the \(2\times2\) minors after adjoining the ones row have gcd 2). The sums have content 6, so \(u=v=2\). The scalar 12 is divisible by \(uv=4\), giving the exact divisor 4. In fact the two distinct possible determinants are 12 and 8. This contrasts with the preceding overlap-limited example.
\end{example}

\begin{example}[The gcd is collective]
For \(A=(1,3)\), \(B=(1,2)^t\), the determinants are 7 and 5, with gcd 1. Neither determinant is a unit, although every prime admits some unit witness locally. The two determinants furnish the B\'ezout identity \(3\cdot5-2\cdot7=1\).
\end{example}

\begin{example}[Full ranks of inputs do not suffice for nonsingularity]
For \(A=(1,1)\), \(B=(1,-1)^t\), both have rank one and primitive lattice, but \(u=0\) because the ones row belongs to \(\row A\) and the row sum of \(B\) vanishes. Every contraction is zero.
\end{example}

\section{Rectangular maximal-minor formula}\label{sec:rectangular}

Let \(A\in R^{r\times N}\) and \(B\in R^{N\times s}\), \(s\ge r\), where \(R=\Z_{(p)}\). Assume \(A\) has full row rank modulo \(p\), and define \(h\) as the minimum of the depth of the ones row in \(\row_R A\) and the valuation of the content ideal generated by the entries of \(\one^tB\). The depth of the ones row is the supremum of nonnegative integers \(k\) with \(\one^t\in\row_R A+p^kR^{1\times N}\). It may be infinite; because \(A\) has a unit minor, its row lattice is a direct summand, and infinite depth is exact membership.

\begin{theorem}[One-sided rectangular divisor]\label{thm:rectangular}
Suppose the affine row-difference space of \(B\) has dimension at least \(r\) over \(\FF_p\). Let \(I_r\) be the ideal generated by all \(r\times r\) minors of \(APB\), for every permutation \(P\). Then
\[
 \boxed{I_r=p^hR}
\]
with \(p^\infty R=0\). In particular, if \(A,B\) are integral, \(A\) is primitive of rank \(r\), and a row-difference matrix of \(B\) has rank at least \(r\) modulo every prime, then their global collective maximal-minor gcd equals \(\gcd(\delta_A,s_B)\), where \(s_B=\cont(\one^tB)\).
\end{theorem}
\begin{proof}
For \(0<h<\infty\) choose a local row \(\ell\) with \(\ell A\equiv\one^t\pmod {p^h}\). It is primitive, so after completing it to an invertible row transformation all entries of the special row of every contraction are divisible by \(p^h\); this gives the lower bound on maximal-minor valuations. For \(h=0\) this lower bound is automatic, and for \(h=\infty\) a fixed nonzero row annihilates every contraction.

For necessity take any finite \(k\ge1\) such that all maximal minors of all contractions vanish modulo \(p^k\). Then every contraction has rank at most \(r-1\) modulo \(p\). By Lemma~\ref{lem:rank} choose one with a unit \((r-1)\)-minor. Invertible row and column operations put it in block form with upper-left \(I_{r-1}\), zero cross-blocks and a final row residual. Each entry of that residual is now an \(r\)-minor, so all are zero modulo \(p^k\). Transform the columns of \(A\) by the same left operation and the assigned rows of \(B\) by the same right operation. Write \(\alpha_i\) for the last coordinate of the transformed \(A\) column at slot \(i\). Among the complementary columns of the transformed \(B\), at least one has nonconstant residues modulo \(p\): otherwise all affine differences would lie in the dimension-\((r-1)\) pivot rowspace. Write \(\beta_i\) for that column coordinate of the assigned row at slot \(i\).

For every transposition consider the maximal minor of its transformed contraction on the leading columns and that chosen complementary column. By the rank-one expansion it equals \((\alpha_i-\alpha_j)(\beta_j-\beta_i)\) modulo \(p^k\). Each such product vanishes. Across different \(\beta_i\bmod p\) classes the second factor is a unit, so the \(\alpha_i\) coincide modulo \(p^k\). The complete multipartite graph of these classes is connected, forcing one common \(\alpha_i\) residue for all slots. It is a unit, because the last transformed row of \(A\) is nonzero modulo \(p\). Thus the ones row lies in the row lattice of \(A\) modulo \(p^k\). The transformed last row of the contraction is zero modulo \(p^k\) and equals \(\sum_i\alpha_i b_i\), forcing the sum of the transformed \(B\) rows to be zero modulo \(p^k\), hence so is their original sum by invertibility. It follows that \(k\le h\). This proves the claimed ideal equality and then its global integral consequence by localization at all primes.
\end{proof}

The proof gives a direct deterministic local witness: when \(h<\infty\), find a contraction of rank at least \(r-1\) modulo \(p\) by rank-increasing swaps. If its maximal-minor valuation exceeds \(h\), the preceding necessity proof at depth \(h+1\) guarantees that a single neighboring transposition attains \(h\). In the global hypothesis, if the column sum of \(A\) vanishes then \(\delta_A\mid N\): apply the coordinate-sum map to the quotient of the ones row, since this map annihilates the row lattice. This recovers a slot-count bound on the possible local obstruction. The affine-rank hypothesis must not be dropped from the direct formula.

\begin{example}[Rectangular example and a missing hypothesis]\label{ex:rectaffine}
Take
\[
 A=\begin{pmatrix}1&1&1&1\\1&-1&0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\\1&1&1\end{pmatrix}.
\]
The row lattice of \(A\) is primitive and contains the ones row. The row differences of \(B\) span dimension at least two over every residue field: the differences of the first and second rows, and of the first and third rows, are independent in all characteristics. Since \(\one^tB=(2,2,2)\), the collective maximal-minor divisor is 2. At the identity the contraction is \(\bigl(\begin{smallmatrix}2&2&2\\1&-1&0\end{smallmatrix}\bigr)\), whose maximal minors already have this gcd.

In contrast let \(r=1,N=2,s=2\), \(A=(1,3)\), \(B=\bigl(\begin{smallmatrix}1&0\\1&0\end{smallmatrix}\bigr)\). Then \(\gcd(\delta_A,s_B)=\gcd(2,2)=2\), yet every contraction equals \((4,0)\), and their collective maximal-minor divisor is 4. The affine difference space of \(B\) has dimension zero. A general rectangular formula must account for such a failure; the frontier theorem below does so without a separate affine-rank hypothesis.
\end{example}

\section{Polynomial factor-free B\'ezout certificates}\label{sec:algorithm}

We strengthen the square formula by constructing a polynomially bounded list of actual permutations whose determinants have exactly the gcd. This is a deterministic algorithm, and it does not require prime factorization. The integer bitsizes in this section are measured in the ordinary binary encoding.

\begin{theorem}\label{thm:witness}
Given \(A\in\Z^{r\times N}\), \(B\in\Z^{N\times r}\), one can compute \(\mathcal{G}(A,B)\) in polynomial bit complexity. If \(\mathcal{G}(A,B)>0\), one can also find a list \(P_1,\ldots,P_t\) of permutation matrices and integral coefficients \(c_1,\ldots,c_t\) such that
\[
 \gcd_i\det(AP_iB)=\mathcal{G}(A,B)
       =\sum_{i=1}^t c_i\det(AP_iB).
\]
The computation, number of permutations and certificate bitsize are polynomial in the explicitly presented matrices. No single determinant is claimed to attain the gcd.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:square} and polynomial integer normal forms \cite{kb}, compute the divisor and saturation factors, with polynomial bitlength witnesses in the quotient congruences. We work first with primitive matrices and let \(g=\mathcal{G}>0\).

\paragraph{Initialization.}
Use rational rank-increasing swaps from Lemma~\ref{lem:rank} until rank is at least \(r-1\). If rank is exactly \(r-1\), some neighboring permutation must have nonzero determinant. Otherwise the corank-one rational adjugate factors into nonzero right and left kernel vectors, and the determinant swap identity makes every product of the corresponding \(\alpha\)- and \(\beta\)-differences zero. Lemma~\ref{lem:partition} then forces one sequence to be constant. That constant is nonzero by full rank of the corresponding input factor. The corresponding kernel relation forces the other input's sum to vanish, giving an exact global annihilator of every contraction. This contradicts \(g>0\). Thus initialization finds a nonzero determinant \(H_0\), whose absolute value is taken as the initial running gcd \(H\).

\paragraph{Composite-modulus rank oracle.}
We repeatedly need rank information at a prime divisor of a composite integer, without knowing any such prime. Given an integer matrix and modulus \(m>1\), carry out elimination with unit pivots modulo \(m\). If a nonzero nonunit entry is encountered in the residual block, replace \(m\) by the proper nontrivial divisor \(\gcd(m,\text{entry})\) and restart. Once a pivot block of units and an identically zero residual block have been obtained, the pivot count is the actual rank modulo every prime divisor of the remaining modulus. Each shrink decreases the modulus by at least a factor of two. Any previously certified rank stays correct under further shrinkage to a nontrivial divisor, because unit pivots and a zero residual block remain so. This oracle uses only modular arithmetic and the Euclidean algorithm.

\paragraph{A strict gcd reduction.}
If \(H>g\), set \(m=H/g>1\), and start with any current contraction. Compute its rank with the composite-modulus oracle, sharing the shrinking modulus among all subsequent transposition scans. If the certified rank is below \(r-1\), scan all transpositions for one with larger certified rank; each rank certificate remains valid under any later shrinkage. If none were found, fix any prime of the surviving modulus solely for the proof: all scanned ranks would then be correct at that prime, contradicting Lemma~\ref{lem:rank}. Repeating gives a permutation \(P\) of rank at least \(r-1\) modulo every prime of a nontrivial divisor \(m'\) of \(H/g\).

Examine the integer determinants of this permutation and its single-transposition neighbors. Some determinant is not divisible by \(H\). To see this, fix any prime \(p\mid m'\), for which \(k=\nu_p(H)>\nu_p(g)\). If the certified rank is \(r\), the current determinant is a unit modulo \(p\), and \(k>0\); it works. Otherwise it has rank \(r-1\). If the overlap scalar strictly limits the valuation in \eqref{eq:local}, the argument proving that formula shows that the current contraction itself attains \(\nu_p(g)<k\). If it does not, then \(\nu_p(g)=h+j\). Were all the star determinants divisible by \(H\), Proposition~\ref{prop:necessary} at depth \(k\) would imply \(k\le h+j\), again a contradiction. This proves the required existence without needing to identify \(p\). Add the found permutation to the list and replace \(H\) by the gcd with its determinant. This decreases \(H\) by a factor at least two while preserving \(g\mid H\).

\paragraph{Termination and complexity.}
After at most \(\lfloor\log_2 |H_0|\rfloor\) strict reductions, the running gcd equals \(g\). Each stage has at most \(r-1\) rank increases, each using at most \(\binom N2\) candidate swaps. All rank oracle calls have modulus at most \(|H_0|\); over a stage at most \(\log_2 |H_0|\) shrinkages occur, and even restarting all integral modular operations each time is polynomial. The bitlengths of actual contraction entries and determinants are polynomial by entrywise dot-product bounds and Hadamard's inequality. Rational ranks and integer determinants are computable by exact elimination, for instance the fraction-free method of Bareiss \cite{bareiss}. Smith/Hermite saturation only introduces polynomial-bitlength entries. Thus the entire algorithm and output list have polynomial complexity. Iterated extended Euclidean computations give the stated B\'ezout coefficients; their bitlength is bounded by the polynomial sum of the operand bitlengths over the list. Finally restore the original inputs: each determinant is multiplied by the same signed factor \(\det U\det V\), so the same permutation list realizes the original gcd and a common sign adjustment yields its nonnegative B\'ezout certificate.
\end{proof}

\section{All rectangular sizes and arbitrary minor degrees}\label{sec:frontier}

The preceding direct formula for maximal minors has an affine-rank premise. Without such a premise one can still compute every collective determinantal ideal in polynomial bit complexity, by combining the square theorem with just a polynomial number of primitive square-output subproblems.

For \(A\in\Z^{m\times N}, B\in\Z^{N\times n}\), put
\[
 \mathcal{G}_k(A,B)=
 \gcd_{\substack{P\in\mathcal{P}_N\\ |I|=|J|=k}}
 \det (APB)[I,J],\qquad \mathcal{G}_0=1.
\]
We take \(\mathcal{G}_k=0\) when no nonzero minor of that size exists. Use Smith forms with multipliers
\[
 U A V=\operatorname{diag}(d_1,\ldots,d_r,0),\qquad
 W B Z=\operatorname{diag}(e_1,\ldots,e_s,0),
\]
understood as rectangular diagonal matrices. Here \(r=\rank_\Q A,\ s=\rank_\Q B\), positive invariant factors satisfy \(d_i\mid d_{i+1}, e_j\mid e_{j+1}\), and \(U,V,W,Z\) are unimodular square matrices of the appropriate orders. Let \(A_0\) be the first \(r\) rows of \(V^{-1}\), \(B_0\) the first \(s\) columns of \(W^{-1}\). If \(k>\min(r,s)\), every such minor is zero. Otherwise set \(I_0=J_0=\{1,\ldots,k\}\) in their respective index grounds and define the one-swap frontiers
\begin{align*}
 \mathcal{F}_A&=\{I_0\}\cup\{I_0\setminus\{i\}\cup\{i'\}:i\le k<i'\le r\},\\
 \mathcal{F}_B&=\{J_0\}\cup\{J_0\setminus\{j\}\cup\{j'\}:j\le k<j'\le s\}.
\end{align*}
Write \(D_I=\prod_{i\in I}d_i\) and \(E_J=\prod_{j\in J}e_j\).

\begin{theorem}[One-Swap Frontier Theorem]\label{thm:frontier}
For \(1\le k\le\min(r,s)\), the exact collective divisor is
\begin{equation}\label{eq:frontier}
 \boxed{\mathcal{G}_k(A,B)=
 \gcd_{\substack{I\in\mathcal{F}_A\\ J\in\mathcal{F}_B}}
 \bigl(D_I E_J\,\mathcal{G}(A_0[I,:],B_0[:,J])\bigr).}
\end{equation}
Thus all rectangular sizes, ranks, minor degrees and zero ideals are covered, using at most \((1+k(r-k))(1+k(s-k))\) primitive square-output divisor evaluations. This number is polynomial even for growing \(k\); integer factorization is unnecessary.
\end{theorem}

\begin{lemma}[Weighted indicator lattice]\label{lem:indicator}
For a positive divisibility chain \(d_1\mid\cdots\mid d_r\), the \(\Z\)-span of all weighted subset indicators \(D_I 1_I\), \(|I|=k\), is generated by their restrictions to \(I\in\mathcal{F}_A\).
\end{lemma}
\begin{proof}
Pair the labels \(b\in I_0\setminus I\) bijectively with \(a\in I\setminus I_0\); let \(l\) be the number of pairs. For each pair let \(I_{ba}=I_0-b+a\). The weight \(D_{I_{ba}}=D_{I_0}(d_a/d_b)\) divides \(D_I\), because \(D_I/D_{I_0}\) is the product of those positive integer ratios. The ordinary indicator identity therefore gives the integral weighted relation
\[
 D_I 1_I=(1-l)\frac{D_I}{D_{I_0}}D_{I_0}1_{I_0}
       +\sum_{(b,a)}\frac{D_I}{D_{I_{ba}}}D_{I_{ba}}1_{I_{ba}}.
\]
The reverse lattice inclusion is immediate.
\end{proof}

\begin{lemma}[Constrained least weight]\label{lem:constraint}
Prescribe optionally one index required to lie in a \(k\)-subset of \([r]\), and optionally one index forbidden (the latter may also be outside \([r]\)). If a valid subset exists, there is a valid \(I'\in\mathcal{F}_A\) whose weight \(D_{I'}\) divides every valid \(D_I\).
\end{lemma}
\begin{proof}
Keep the required index if present, discard the forbidden index if in range, and fill remaining places with the least available indices. The sorted free indices in this choice are termwise no greater than in any other valid subset, proving the divisibility. Compared with \(I_0\), at most one label changes: if a required outside label and forbidden inside label both occur as constraints, swap them; if only one constraint fails, insert or remove the single necessary label, filling with the least available free choice. If both already hold no change is needed. The cases where a valid subset cannot exist are excluded by hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frontier}]
Unimodular row and column transformations preserve the ideal generated by all minors of a fixed size, by Cauchy--Binet in both directions. The transformed contraction \(U(APB)Z\) has only the nonzero block \(D_A A_0 P B_0 D_B\) with \(D_A=\operatorname{diag}(d_i)\), \(D_B=\operatorname{diag}(e_j)\). Consequently the defining gcd of \(\mathcal{G}_k\) equals the full-subset version of \eqref{eq:frontier}, with all \(k\)-subsets \(I,J\). Each selected primitive subbasis of \(A_0,B_0\) is part of a full unimodular basis, so the primitive square formula applies with no further saturation.

Introduce full ones coordinates \(\alpha=\one^t V,\ \beta=W\one\), and sums \(a_i'=(A_0\one)_i,\ b_j'=(\one^t B_0)_j\). For any subsets \(I,J\) of size \(k\) put
\begin{align*}
 u_{IJ}&=\gcd\bigl(\{\alpha_i:i\in[N]\setminus I\},\{b_j':j\in J\}\bigr),\\
 v_{IJ}&=\gcd\bigl(\{\beta_j:j\in[N]\setminus J\},\{a_i':i\in I\}\bigr),\\
 \omega_{IJ}&=\sum_{i\in I,\ j\in J}\alpha_i(A_0B_0)_{ij}\beta_j.
\end{align*}
The omitted coordinate gcd is exactly the ones-class content in the free quotient by the selected subbasis; the sum coordinates are the other two contents. The vectors \(\ell=\alpha_I,\ q=\beta_J\) satisfy the square theorem's congruences since the gcds of omitted coordinates divide the corresponding errors from the ones vector. Thus even if \(u_{IJ}v_{IJ}=0\) one has the unified formula
\[
 \mathcal{G}(A_0[I,:],B_0[:,J])=\gcd(u_{IJ}v_{IJ},\omega_{IJ}).
\]
In the zero case, for instance \(u_{IJ}=0\), the identities \(\alpha_IA_0[I,:]=\one^t\) and \(\one^t B_0[:,J]=0\) give \(\omega_{IJ}=0\), so this agrees with Theorem~\ref{thm:square}.

It remains to show that the full-subset gcds of the weighted scalars and of the weighted products \(u_{IJ}v_{IJ}\) can each be restricted to the frontiers. First, \(D_I E_J\omega_{IJ}\) is a bilinear pairing of \(D_I1_I,E_J1_J\) against the matrix with entries \(\alpha_i(A_0B_0)_{ij}\beta_j\). Lemma~\ref{lem:indicator} on both sides therefore gives exactly the same generated integral ideal when restricted to the frontiers.

Second, \(u_{IJ}v_{IJ}\) is the gcd of all products of one entry in the defining list for \(u_{IJ}\) and one in that for \(v_{IJ}\). Fix any such elementary product at arbitrary \(I,J\). Its chosen entries impose at most one compulsory inclusion and at most one compulsory exclusion on each subset: omitted \(\alpha_i\) or \(\beta_j\) imposes exclusion, and included \(a_i'\) or \(b_j'\) imposes inclusion. Lemma~\ref{lem:constraint} finds a frontier pair \(I',J'\) preserving those choices and with \(D_{I'}\mid D_I,\ E_{J'}\mid E_J\). The gcd of all weighted \(u_{I'J'}v_{I'J'}\) on the frontiers divides the preserved weighted elementary product with weights \(D_{I'},E_{J'}\), hence with weights \(D_I,E_J\). This holds for every elementary product, including zero ones. The reverse divisibility follows since the frontiers are contained in the full subset families.

Combining the two gcd identities proves \eqref{eq:frontier}. The Smith multiplier matrices have polynomial bitsizes by \cite{kb}; all products contain at most polynomially many polynomial-bit entries and all square formulas can be evaluated directly from the displayed contents and scalars. Thus the claimed number and bit complexity of evaluations suffice. All minor degrees can be computed using the same two Smith forms.
\end{proof}

In particular the direct rectangular formula in Theorem~\ref{thm:rectangular} is useful for completely primitive affine-full cases, but \eqref{eq:frontier} no longer requires that premise for a global collective ideal. The frontier is formed in transformed output coordinates; it is not asserted that the analogous one-swap family of arbitrary original row and column indices suffices.

\begin{theorem}[Actual original-minor certificates]\label{thm:minorcertificate}
For the general rectangular data and any \(k\) with \(\mathcal{G}_k>0\), there is a deterministic polynomial-time factor-free construction of a polynomial-size list of actual signed original minor values \(D_\ell=\det(AP_\ell B)[I_\ell,J_\ell]\) and integers \(c_\ell\) satisfying
\[
 \mathcal{G}_k=\gcd_\ell D_\ell=\sum_\ell c_\ell D_\ell .
\]
This holds for variable \(k\), with witness permutations, row indices, column indices and coefficients all of polynomial total bitsize.
\end{theorem}
\begin{proof}
For each frontier pair in \eqref{eq:frontier}, use Theorem~\ref{thm:witness} on the selected square-output subbases if their divisor is positive. Multiply its determinant list by \(D_I E_J\). We obtain a polynomial-size list of nonzero transformed \(k\)-minors of \(U(APB)Z\), each with its own permutation, whose collective gcd is \(\mathcal{G}_k\). Pairs with zero divisor can be omitted. This already certifies that the gcd of all original \(k\)-minors at just these permutations equals \(\mathcal{G}_k\), since Cauchy--Binet identifies the original and transformed ideals at each fixed permutation. To produce a sparse list of explicit original minor values instead of using the entire ideal at each permutation, use the following descent.

Suppose a specified minor of \(U M Z\) with row set \(I\) and column set \(J\) is not divisible by an integer \(H>1\), where \(M=APB\) for the corresponding fixed \(P\). The selected matrix is \(U[I,:] M Z[:,J]\). Its first row is an integer linear combination of all original rows of \(M Z[:,J]\); by multilinearity of the determinant, at least one choice of an individual row keeps the determinant nonzero modulo \(H\). Test at most \(m\) choices and fix such a row. Repeat successively for all \(k\) rows, keeping the already chosen rows and still unexpanded later rows. They must be distinct, since a repeated row forces zero determinant. Next perform the same multilinear descent on the \(k\) columns, now testing at most \(n\) original columns per choice. This produces a genuine original minor, still nonzero modulo \(H\), in at most \(k(m+n)\) determinant tests. Sorting selected indices changes only the sign. No division in the residue ring is used. The same proof works with the zero ideal in place of \(H\Z\), meaning exact nonzero tests over \(\Z\).

Initialize using any nonzero transformed minor from the combined list and descend to a nonzero original minor by the zero-ideal version. Let \(H\) be its absolute value. If \(H>\mathcal{G}_k\), some member of the transformed list is not divisible by \(H\), since the list has gcd \(\mathcal{G}_k\). Apply the descent at that member's fixed permutation to find an original minor not divisible by \(H\); append it and replace \(H\) by the gcd with its signed value. The running gcd remains a positive multiple of \(\mathcal{G}_k\) and strictly decreases by a factor at least two at every step. Thus the list has at most \(1+\lfloor\log_2 H_{\mathrm{initial}}\rfloor\) members. Hadamard's inequality bounds the initial value's bitlength by a polynomial in the original matrix input, and all linear combinations during descent have polynomial bitsizes because the Smith multipliers do. Polynomially many extended Euclidean computations give the stated B\'ezout coefficients as in Theorem~\ref{thm:witness}. If \(\mathcal{G}_k=0\), the formula proves global vanishing and no positive witness certificate is needed; \(k=0\) has the empty minor certificate 1.
\end{proof}

\section{A generic balanced pencil and the collective Smith spectrum}\label{sec:balanced}

The collective determinantal ideals of the finite permutation family can also be realized by the coefficient ideals of a single symbolic matrix. This observation gives a structural consequence across distinct minor degrees, rather than a separate formula for each degree.

Call a matrix \(C\) \emph{balanced} if all its row and column sums have one common value \(\lambda\). Over any commutative ring the full linear module of balanced matrices is parameterized by
\begin{equation}\label{eq:pencil}
 C(t)=t_0 I_N+\sum_{1\le i,j<N}t_{ij}(e_i-e_N)(e_j-e_N)^t,
 \qquad \lambda=t_0 ,
\end{equation}
where the \(e_i\) are the standard column vectors. Indeed subtracting \(\lambda I_N\) gives zero row and column sums, and its upper-left \((N-1)\times(N-1)\) block determines the remaining entries by subtraction. No division by \(N\) occurs. Every permutation matrix is an integer specialization with \(t_0=1\).

For rectangular \(A,B\), let \(H_k\) be the gcd of every integer coefficient of every \(k\)-minor polynomial of \(A C(t)B\), with conventions as for \(\mathcal{G}_k\).

\begin{theorem}[Balanced Pencil Principle]\label{thm:pencil}
For every integral \(A,B\) of compatible sizes and every minor degree \(k\),
\[
 \boxed{H_k=\mathcal{G}_k(A,B).}
\]
In particular replacing permutations by all balanced integer matrices gives the same collective ideals; even the coefficients of the generic balanced pencil introduce no extra arithmetic freedom.
\end{theorem}
\begin{proof}
First take square output. A rank-deficient input makes the determinant polynomial identically zero. Otherwise the saturation factors multiply all polynomial coefficients and all evaluated determinants by the same signed integer, so assume primitive factors. If \(u=0\) or \(v=0\), the exact row or column annihilator proved before Theorem~\ref{thm:square}'s formula remains an annihilator for \(AC(t)B\), since a balanced matrix acts on the ones row and column by \(t_0\). Thus the determinant vanishes identically in these cases. Otherwise fix a prime \(p\) and use the square theorem's \(h=\nu_p u,\ j=\nu_p v,\ \ell,q\).

Over \(\Z_{(p)}[t]\) the first coordinate vector \(\ell A C(t)B\) is divisible by \(p^h\) coefficientwise, because its congruence is to \(t_0\one^tB\); similarly \(A C(t)Bq\) is divisible by \(p^j\). Positive-depth vectors are locally primitive, so use the same constant invertible row and column transformations as in the proof of \eqref{eq:local}. If one depth is zero, every coefficient of the determinant is divisible by \(p^{h+j}\). If both depths are positive, the overlap obeys
\[
 \ell A C(t)Bq
 = t_0\bigl(N+p^h x\one+p^j\one^t y\bigr)
       +p^{h+j}xC(t)y
 \equiv t_0\ell ABq\pmod{p^{h+j}}
\]
with \(x,y\) as in that proof. Terms of the determinant not using the overlap are divisible coefficientwise by \(p^{h+j}\); every overlap term is divisible by \(p^{\min(h+j,\nu_p(\ell ABq))}\). By \eqref{eq:local} the actual orbit gcd divides each coefficient at every prime. Conversely specializing \eqref{eq:pencil} at permutations expresses each actual determinant as an integral linear combination of the coefficients, so the two ideals agree. This proof concerns coefficient content, not merely the gcd of the integer values of a polynomial.

For general rectangular outputs apply the square result to each selected row/column pair of size \(k\), allowing arbitrary saturated or rank-deficient subfactors, then take gcd over the row/column pairs. The same pencil applies to every such polynomial, independent of \(k\).
\end{proof}

\begin{corollary}[Smith divisibility]\label{cor:smithchain}
Let \(R_0=\max_P\rank_\Q(APB)\). Then \(\mathcal{G}_k>0\) for \(0\le k\le R_0\), and \(\mathcal{G}_k=0\) thereafter. The positive-prefix quotients
\[
 q_k=\mathcal{G}_k/\mathcal{G}_{k-1},\qquad 1\le k\le R_0,
\]
are positive integers with \(q_k\mid q_{k+1}\) for \(1\le k<R_0\). Thus the collective divisor sequence defines a legitimate Smith invariant-factor sequence.
\end{corollary}
\begin{proof}
For each prime \(p\), the localization \(\Z[t]_{(p)}\) at the prime ideal generated by \(p\) is a discrete valuation ring: a nonzero polynomial factors as \(p^a\) times a polynomial with a unit coefficient modulo \(p\), which is invertible in this local ring. Its valuation on polynomials is exactly the minimum coefficient valuation. Apply ordinary Smith form over this discrete valuation ring to \(AC(t)B\), with fraction-field rank \(R_0'\). The coefficient equality in Theorem~\ref{thm:pencil} shows \(R_0'=R_0\) by nonvanishing minors, and gives
\[
 \nu_p(\mathcal{G}_k)=\sigma_{p,1}+\cdots+\sigma_{p,k},
 \qquad 0\le\sigma_{p,1}\le\cdots\le\sigma_{p,R_0}
\]
for the local invariant-factor valuations. Taking differences proves both integrality and divisibility at every prime.
\end{proof}

A simultaneous local attainment statement holds for balanced matrices over sufficiently large residue fields. For each \(1\le k\le R_0\) choose a minor polynomial whose coefficient-content valuation equals \(\nu_p(\mathcal{G}_k)\). Normalize by that power of \(p\) and reduce modulo \(p\). The product of these normalized polynomials is nonzero over \(\FF_p\), of total degree at most \(R_0(R_0+1)/2\). By the elementary polynomial grid bound (induct on the variables by treating the polynomial as univariate in the last variable), every finite extension of cardinality greater than this degree has a point where the product is nonzero. Lift the parameters to the ring of integers of the corresponding unramified extension of \(\Q_p\). One balanced specialization attains all collective valuations at \(p\). If \(p>R_0(R_0+1)/2\), the original residue field suffices and the lifts can be ordinary integers. For finitely many such large primes, combining the selected parameter residues by the Chinese remainder theorem yields one integer balanced matrix simultaneously attaining the local profiles at those primes. This is not a statement about one actual permutation.

\begin{example}[No simultaneous minimizing permutation]\label{ex:incompatible}
Let
\[
 A=\begin{pmatrix}-2&-2&2\\-2&1&-2\end{pmatrix},\qquad
 B=\begin{pmatrix}1&-2\\2&2\\2&-2\end{pmatrix}.
\]
Order the assigned rows of \(B\) by the displayed permutation list. The individual entry gcds and determinants are
\[
\begin{array}{c|rrrrrr}
 \text{order}&123&132&213&231&312&321\\ \hline
 \text{entry gcd}&2&2&1&2&1&2\\
 \det(APB)&-36&52&-24&-4&88&-76
\end{array}
\]
giving local pairs \((\nu_2(\text{entry gcd}),\nu_2(\det))=(1,2)\) four times and \((0,3)\) twice. Thus the collective determinantal valuations are \((0,2)\), not achieved together by any actual permutation. The associated collective invariant-factor valuations are likewise \((0,2)\), since the first is zero. Adding arbitrary multiples of 16 to all entries of the inputs preserves these low valuations, so the incompatibility holds in infinite arithmetic families. The generic-pencil result is not contradicted: it describes the collective arithmetic rather than simultaneous individual permutation attainment.
\end{example}

\section{Arbitrary fields, the universal rank locus, and PIDs}\label{sec:ranklocus}

\begin{theorem}[Maximum rank over every field]\label{thm:maxrank}
Let \(A\) and \(B\) have sizes \(m\times N\) and \(N\times n\) over an arbitrary field \(K\), with \(N\ge1\). Put \(r=\rank A,\ s=\rank B,\ a=\min(r,s)\). If \(a=0\), every contraction vanishes. Otherwise put
\[
 L:\ \one^t\in\row A,\quad \one^tB=0;
 \qquad
 R:\ \one\in\col B,\quad A\one=0 .
\]
Then
\[
 \max_P\rank(APB)=
 \begin{cases}
 a-1 &\text{if }(r\le s\text{ and }L)\text{ or }(s\le r\text{ and }R),\\
 a &\text{otherwise}.
 \end{cases}
\]
Moreover, below this maximum a rank-increasing transposition always exists.
\end{theorem}
\begin{proof}
Reduce the two matrices by invertible output transformations and discard zero rows and columns; the conditions in the statement do not change. By transposition suppose \(r\le s\), so the reduced matrices have full row and column ranks \(r,s\). At any permutation write \(M=\sum_i a_i b_i\), with \(a_i\) the columns and \(b_i\) the assigned rows. A swap adds \((a_i-a_j)(b_j-b_i)\). If both differences have nonzero images modulo \(\col M\) and \(\row M\), respectively, a pivot chart exhibits a nonzero minor of order \(\rank M+1\).

Assume no rank increase is possible, and write \(d=\rank M\). The affine differences of the \(b_i\) span a space of dimension at least \(s-1\), since adjoining one row spans \(K^s\). If \(d<r-1\), the projected rows cannot all be equal in \(K^s/\row M\). Distinct-value classes of these images determine a connected complete multipartite graph. Its every edge forces equal projected \(a_i\) in \(K^r/\col M\), so all projected columns are equal. Since the columns span \(K^r\), this implies \(r-d\le1\), a contradiction.

If \(d=r-1\) and \(s>r\), the projected row images are again nonconstant. The same argument shows all projected columns equal. A nonzero left null row of \(M\) then takes one constant value on each \(a_i\), and the value is nonzero by full row rank. Scaling the row gives a combination equal to \(\one^t\); multiplication by \(PB\) yields \(\one^tB=0\). Thus \(L\) holds. If \(s=r\) and projected row images are nonconstant, the same gives \(L\); otherwise a right null column of \(M\) takes one nonzero constant value on all \(b_i\), which similarly gives \(R\). Conversely either obstruction at its limiting dimension annihilates a fixed nonzero row or column of every reduced contraction and forces the stated rank bound. These arguments apply to any current permutation with no increasing swap, proving the constructive assertion as well.
\end{proof}
Testing all \(\binom N2\) transpositions per rank increase gives a polynomial number of field-rank tests, even over the smallest finite fields.

For a matrix \(D\) over a commutative ring \(S\) with identity, write \(I_k(D)\) for its ideal of \(k\)-minors (zero for unavailable minor sizes). Set
\[
\begin{aligned}
 J_k&=\sum_P I_k(APB),\\
 L_k&=I_{k+1}\left(\begin{bmatrix}A\\\one^t\end{bmatrix}\right)
      +(\text{entries of }\one^tB),\\
 R_k&=I_{k+1}([B\mid\one])+(\text{entries of }A\one).
\end{aligned}
\]

\begin{corollary}[Universal radical rank locus]\label{cor:radical}
For every commutative ring with identity and \(k\ge1\),
\[
 \sqrt{J_k}=\sqrt{I_k(A)}\ \cap\ \sqrt{I_k(B)}
                 \ \cap\ \sqrt{L_k}\ \cap\ \sqrt{R_k},
 \qquad
 J_k\subseteq I_k(A)I_k(B)\cap L_k\cap R_k .
\]
The radical equality describes the entire reduced rank-loss locus, not necessarily its nonreduced scheme structure.
\end{corollary}
\begin{proof}
At any prime ideal \(\mathfrak p\), reduce to the fraction field of \(S/\mathfrak p\). Joint rank loss below \(k\) is equivalent by Theorem~\ref{thm:maxrank} to at least one of: \(\rank A<k\), \(\rank B<k\), \(\rank[A;\one^t]\le k\) with \(\one^t B=0\), or \(\rank[B\mid\one]\le k\) with \(A\one=0\). Indeed, once both ranks are at least \(k\), each last condition means its corresponding rank is exactly \(k\) and its fixed obstruction holds. Thus the prime ideals containing \(J_k\) are the union of the four sets of prime ideals containing the displayed ideals. Intersecting proves the radical identity.

Cauchy--Binet gives the product containment. To see the containment in \(L_k\), work over \(S/L_k\). For any wedge \(w\) of \(k\) rows of \(A\), the appended minors say \(w\wedge\one^t=0\). The ones row spans a free direct summand, with complement the submodule of rows of last coordinate zero. The exterior direct-sum decomposition shows \(w=\one^t\wedge u\) for some \(u\); this uses no division by a nonunit. Its pairing with every wedge of \(k\) columns of \(PB\) therefore vanishes because \(\one^t PB=\one^tB=0\). The containment in \(R_k\) is symmetric. Minor sizes exceeding \(N\) vanish by Cauchy--Binet.
\end{proof}

\begin{theorem}[Principal ideal domain extension]\label{thm:pid}
The square divisor formula in Theorem~\ref{thm:square}, the One-Swap Frontier Theorem~\ref{thm:frontier}, and the Balanced Pencil Principle~\ref{thm:pencil} hold over any principal ideal domain, with gcd interpreted as a generator up to a unit. The nonzero collective invariant-factor prefix also satisfies Smith divisibility.
\end{theorem}
\begin{proof}
For rank-deficient square factors the claim is immediate. Otherwise saturation and unimodular completions exist by Smith form over a PID. Over its fraction field, Theorem~\ref{thm:maxrank} says the zero ideal occurs exactly in the fixed annihilator cases \(u=0\) or \(v=0\). For a nonfield PID, localize at a nonzero prime, giving a DVR with uniformizer \(\pi\). Every step of the local square proof uses only unit pivots, congruences modulo powers of the uniformizer, free-module saturation, determinant and adjugate identities, and the connected residue-class graph. In particular no numerical property of a rational prime is used, so replacing \(p\) by \(\pi\) gives the same local valuation formula over this DVR, including the case of residue characteristic dividing \(N\). The integer congruence witnesses are replaced by witnesses over the PID, obtained from the primitive lattice quotient in the identical manner. Nonzero principal ideals are determined by these valuations; the field case follows directly from the maximum-rank result.

The Smith-weighted frontier proof uses only divisibility chains, multiplication of generators up to units, and bilinear identities among coefficients, so it extends verbatim. The balanced coefficient proof also uses only DVR divisibility and exact annihilators; its reverse inclusion comes from evaluating at permutations over the PID. For the Smith chain one uses the DVR localizations of the polynomial ring at the prime ideals generated by \(\pi\), whose valuation is minimum coefficient valuation. In the field case every nonzero divisor is a unit.
\end{proof}
For example, over \(K[T]\) this computes the full polynomial gcd of every order of minors across all permutations, including multiplicities of common zeros. The count of frontier subproblems is polynomial in dimensions over a PID. The integer bit-complexity bounds in Section~\ref{sec:algorithm} and the effective integer certificates are not automatically complexity theorems for an arbitrary representation of an arbitrary PID. Neither the principal formula nor the radical identity establishes exact nonprincipal multiplicities.

\section{A local certificate and the alternating one-transposition principle}\label{sec:localparity}

We now work over a valuation domain \(R\) with fraction field \(K\), value group \(\Gamma\), and valuation \(\nu:K\to\Gamma\cup\{\infty\}\). The group need not be discrete. Let \(S_N\) and \(A_N\) denote the symmetric and alternating permutation groups, including their permutation-matrix actions; the sign is the abstract permutation sign, also in characteristic two. For compatible matrices and \(k\ge1\), put
\[
 d_k(P)=\min_{|I|=|J|=k}\nu(\det (APB)_{I,J}),\qquad
 g_{H,k}=\min_{P\in H}d_k(P)\quad(H=S_N,A_N).
\]
An empty minimum is \(\infty\). Over the integers these are the valuations of the respective determinantal divisors, written \(G_{H,k}\) without ambiguity. In particular \(G_{S_N,k}=\mathcal G_k\).

\begin{theorem}[Alternating One-Transposition Principle]\label{thm:evenstar}
For arbitrary compatible matrices over \(K\), suppose \(P_0\) attains \(g_{S_N,k}\). If \(g_{S_N,k}=\infty\), both minima are infinite. If the minimum is finite and \(P_0\) is even, it also attains \(g_{A_N,k}\). Otherwise
\[
 \boxed{\displaystyle g_{A_N,k}=\min_{1\le i<j\le N}d_k(t_{ij}P_0),}
\]
where \(t_{ij}\) interchanges coordinates \(i,j\).
\end{theorem}

\begin{theorem}[Radius-two valuation certificate]\label{thm:radius}
Suppose \(d_k(P_0)<\infty\). Then \(P_0\) attains \(g_{S_N,k}\) if and only if none of its single-transposition neighbors or the neighbors \(t_{iN}t_{jN}P_0\) with \(i\ne j<N\) strictly lowers \(d_k\). Thus a list of \(O(N^2)\) neighbors suffices to certify global optimality.
\end{theorem}

The two theorems use the same local compression. The following identity is a triangular form of the classical compact-WY representation for products of reflections \cite{wy,compactwy}; we include its short proof because it works in every characteristic without dividing by two.

\begin{lemma}[Transposition-word identity]\label{lem:word}
For roots \(u_i=e_{a_i}-e_{b_i}\), write \(U=[u_1,\ldots,u_d]\) and \(T\) for the upper unitriangular matrix with \(T_{ij}=u_i^tu_j\) for \(i<j\). Then
\[
 t_1\cdots t_d=I-UT^{-1}U^t,\qquad T+T^t=U^tU.
\]
If \(A,B\) have square output, \(M=AP_0B\) is invertible, and \(L=P_0BM^{-1}A\), we obtain
\begin{equation}\label{eq:wordratio}
 \frac{\det(A t_1\cdots t_d P_0 B)}{\det M}
       =\det(T-U^tLU).
\end{equation}
\end{lemma}
\begin{proof}
Each \(t_i=I-u_i u_i^t\). On adjoining a final root \(u\) the triangular matrix is augmented by the upper-right column \(U^tu\); its block inverse proves the first identity by multiplication. The second follows from \(u_i^tu_i=2\). Sylvester's determinant identity, applied after dividing out \(M\), gives \eqref{eq:wordratio} since \(\det T=1\).
\end{proof}

\begin{lemma}[Integral root compression]\label{lem:compress}
In the square-output setting with \(M\) invertible, put \(F=[e_1-e_N,\ldots,e_{N-1}-e_N]\), \(X=F^tLF\). All permutation determinant ratios are integral if and only if \(X\in R^{(N-1)\times(N-1)}\). It suffices to test the ratios for all transpositions and for \(t_{iN}t_{jN}\), \(i\ne j<N\).
\end{lemma}
\begin{proof}
The single-swap ratios are \(1-Q(u)\) with \(Q(u)=u^tLu\). For \(f_i=e_i-e_N\), they give \(X_{ii}\in R\), and testing \(f_i-f_j\) gives \(X_{ij}+X_{ji}\in R\). The two-star product has ratio
\[
 \det\begin{pmatrix}1-X_{ii}&1-X_{ij}\\-X_{ji}&1-X_{jj}\end{pmatrix}.
\]
If \(X_{ij}\) has negative valuation, integrality of the sum implies that \(X_{ji}\) has the same negative valuation. The product \((1-X_{ij})X_{ji}\) then has strictly negative valuation, whereas the diagonal product is integral. They cannot cancel to an integral value. Thus \(X\) is integral. Conversely every root is an integral combination of the columns of \(F\); equation \eqref{eq:wordratio} gives integral ratios for every word as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:evenstar} for square output]
At a symmetric minimizer every permutation ratio is integral; Lemma~\ref{lem:compress} applies. Assume \(P_0\) is odd. Set \(\delta=\min_{i<j}\nu(1-Q(e_i-e_j))\ge0\). If \(\delta=0\) a minimizing swap already proves the assertion. If \(0<\delta<\infty\), let \(J\) be the principal ideal generated by a minimizing nonzero swap ratio; for \(\delta=\infty\) set \(J=0\). Testing the roots \(f_i\) and \(f_i-f_j\) gives
\[
 X_{ii}\equiv1,\qquad X_{ij}+X_{ji}\equiv1\pmod J\quad(i\ne j).
\]
The integral quadratic \(Q\) on the root lattice therefore agrees modulo \(J\) with
\[
 q_0(z)=\sum_i z_i^2+\sum_{i<j}z_i z_j
\]
in the \(F\)-coordinates. Its polar form has Gram matrix \(F^tF\). Consequently for every word, \(T-U^tLU\) is strictly alternating modulo \(J\): its diagonal is zero and opposite entries sum to zero. If the word represents an odd permutation, its length is odd. The determinant of every odd-size alternating matrix is identically zero over every commutative ring, including characteristic two: prove this polynomial identity over \(\Q\) in independent strictly upper entries with negatives below; its integer coefficients are therefore all zero, and the identity specializes to \(R/J\). Equation \eqref{eq:wordratio} now shows that every even neighbor in the entire group has ratio in \(J\); a single swap attains the defining minimum of \(J\). This proves the claimed equality, also for infinite \(\delta\).
\end{proof}

For the square-output case of Theorem~\ref{thm:radius}, at an invertible contraction local optimality simply says that the tested ratios have nonnegative valuations. Lemma~\ref{lem:compress} is exactly the required equivalence.

\begin{lemma}[Gauss projection of original minors]\label{lem:gaussproject}
Let \(A\) be \(m\times N\) and \(B\) be \(N\times n\). For feasible \(k\) take independent matrices of variables \(E\) of size \(k\times m\) and \(H\) of size \(n\times k\), and equip \(K(E,H)\) with the Gauss valuation extending \(\nu\). Then, for each permutation,
\[
  \nu_{\rm Gauss}(\det(EAPBH))=d_k(P).
\]
\end{lemma}
\begin{proof}
By Cauchy--Binet the polynomial is the sum over \(I,J\) of
\(\det E_{[:,I]}\det (APB)_{I,J}\det H_{[J,:]}\).
Distinct pairs have disjoint monomial supports: each monomial records exactly its set of \(E\)-column and \(H\)-row labels. Within a pair every monomial has coefficient equal to the original minor up to sign. Thus the minimum coefficient valuation gives exactly the desired value, including the zero polynomial case. The Gauss rule is multiplicative because after removing coefficients of minimum value the residue polynomial ring is a domain.
\end{proof}

Apply the square theorems to \(EA,BH\) over this extension: they prove Theorems~\ref{thm:evenstar} and \ref{thm:radius} at all rectangular sizes. This step is essential; applying a determinant result to just one chosen original minor would not justify insensitivity to the other row and column choices.

\begin{corollary}[Field rank under an even permutation]\label{cor:evenrank}
Over every field, if an odd permutation \(P_0\) maximizes \(\rank(APB)\) over \(S_N\), some \(t_{ij}P_0\) maximizes it over \(A_N\). The alternating maximum is either the symmetric maximum or one less (and is zero when the symmetric maximum is zero).
\end{corollary}
\begin{proof}
Use the trivial valuation in Theorem~\ref{thm:evenstar} at the symmetric maximum rank \(k\). If no even permutation attains \(k\), each single swap changes the matrix by at most rank one and hence attains \(k-1\). If \(k=0\) there is nothing to prove.
\end{proof}

\section{Factor-free local gcd descent}\label{sec:localgcd}

The proof above gives a second algorithm for the symmetric problem, independent of the Smith-weighted frontier in Section~\ref{sec:frontier}, and an algorithm for the even-permutation problem. No factorization, enumeration of primes or enumeration of all permutations is needed. A factor-free descent must not confuse minimization at one prime with minimization of the absolute determinant.

\begin{lemma}[Finite-state gcd descent]\label{lem:gcd}
Let \(\mathcal S\) be a finite set of states, each with a nonnegative integer value \(f(s)\) of at most \(L\) bits. For each nonzero state suppose a computable neighborhood is provided, such that for every prime \(p\), if \(s\) is not a global \(p\)-valuation minimizer, some neighbor has strictly smaller valuation. Given one nonzero state, the gcd of all state values can be computed without factoring by inspecting \(O(L^2)\) neighborhoods and retaining at most \(1+L\) states. If evaluation and neighborhood listing are polynomial-bit algorithms, so is this computation.
\end{lemma}
\begin{proof}
Maintain a list \(W\) of states with positive gcd \(g\). Inspect neighborhoods of every state in \(W\) and take \(g'\), the gcd of their values together with the old values. If \(g'=g\), for every prime \(p\) there is a state \(s\in W\) with \(\nu_p(f(s))=\nu_p(g)\); no inspected neighbor lowers this valuation. The local hypothesis proves global optimality at that prime. Thus \(g\) is the true gcd. If \(g'<g\), then \(g'\) is a positive proper divisor of \(g\) and hence \(g'\le g/2\). Compress the extended list by retaining one first nonzero value and only those subsequent values that strictly decrease the running gcd. The resulting list has at most \(1+L\) elements and the same gcd. After at most \(L\) such rounds the algorithm stops. Extended Euclid on the retained values also gives B\'ezout coefficients. Indeed, at each step its two input integers have at most \(L\) bits and one can choose its two B\'ezout coefficients with \(O(L)\) bits. Since at most \(1+L\) retained values are combined, multiplying the previous coefficient vector by a new coefficient at each step gives final coefficient bit lengths \(O(L^2)\). This is polynomial in \(L\).
\end{proof}

\begin{theorem}[Symmetric and alternating collective divisor algorithms]\label{thm:localalgorithm}
For explicit integer \(A,B\) and any feasible \(k\), both \(G_{S_N,k}\) and \(G_{A_N,k}\) are computable in deterministic polynomial bit time by local gcd descent. Each has a polynomial-size certificate consisting of actual original \(k\)-minor values and an integral B\'ezout combination.
\end{theorem}
\begin{proof}
First use rank-increasing transpositions over \(\Q\) (Theorem~\ref{thm:maxrank}) to reach maximum rank, starting at the identity. At most \(\min(m,n)\) successful rank increases occur, each testing at most \(\binom N2\) swaps. If the maximum is below \(k\), both collective ideals are zero. Otherwise set \(f(P)=d_k^{\Z}(APB)\), the ordinary nonnegative integer determinantal divisor of that matrix, computable by a polynomial-bit Smith algorithm \cite{kb}. All entries and minors have polynomial bit length by the determinant bound, and the same is true of \(f\). Use Lemma~\ref{lem:gcd} with the radius-two neighborhood from Theorem~\ref{thm:radius}, which is independent of \(p\). This finds a family \(W\) of permutations whose individual divisors have gcd \(G_{S_N,k}\).

Keep each even member of \(W\), and replace each odd member by all its single-transposition neighbors, forming a family \(W^+\) of even permutations. Given any prime, some member of \(W\) attains the symmetric minimum valuation. Theorem~\ref{thm:evenstar} then shows that some member of \(W^+\) attains the alternating minimum, where the minimizing neighbor may depend on the prime and where the original minimizing minor may change. It follows that
\[
 G_{A_N,k}=\gcd_{P\in W^+}d_k^{\Z}(APB).
\]
This identity also detects a zero alternating divisor: if some even contraction has rank at least \(k\), the theorem applied at any prime guarantees a retained even contraction of rank at least \(k\). The cardinality of \(W^+\) increases by at most \(\max(1,\binom N2)\). Ordinary Smith computation and integer gcd complete the numerical part of the proof.

For actual original minors of each candidate matrix, apply the following lemma and the same finite-state gcd algorithm. Combining the returned lists and applying extended Euclid produces certificates for both groups.
\end{proof}

\begin{lemma}[Original-minor radius-two certificate]\label{lem:fixedminor}
Let \(D\) be an arbitrary matrix over a valued field and \(C\) a nonzero selected square minor of order \(k\) (we use \(C\) for its submatrix). If none of the minors obtained by replacing one chosen row, one chosen column, or one chosen row and one chosen column simultaneously has smaller valuation, then \(\det C\) has globally minimal valuation among all original minors of order \(k\).
\end{lemma}
\begin{proof}
Reorder the selected rows and columns to the front, and partition
\[
 D=\begin{pmatrix}C&Y\\Z&W\end{pmatrix},\quad
 F_0=ZC^{-1},\quad H_0=C^{-1}Y,\quad S=W-ZC^{-1}Y.
\]
The single-row and single-column replacement ratios (up to signs) are the entries of \(F_0,H_0\), so both matrices are integral. The ratio for simultaneously replacing row \(i\) and column \(j\) by row \(a\) and column \(b\) outside the selected sets, placing them at the replaced indices, is
\[
 (F_0)_{ai}(H_0)_{jb}+(C^{-1})_{ji}S_{ab}.
\]
Indeed the new row and column have the linear-combination parts from \(F_0,H_0\), and the residual entry \(S_{ab}\) contributes its cofactor; multilinearity gives the formula. Thus all products \((C^{-1})_{ji}S_{ab}\) are integral. Integral unimodular shears reduce \(D\) to \(\operatorname{diag}(C,S)\). Finite matrices over a valuation domain admit Smith diagonalization by a minimum-valuation pivot, clearing its row and column and recursing; fractional matrices can first be scaled by a common denominator. If \(\alpha\) is the largest Smith valuation of \(C\), the minimum valuation of entries of \(C^{-1}\) is \(-\alpha\). Every entry of \(S\) therefore has valuation at least \(\alpha\). The \(k\) smallest Smith valuations of the block diagonal are those of \(C\), so the minimum \(k\)-minor valuation equals \(\nu(\det C)\). Empty blocks and zero residual matrices are covered by the same reasoning.
\end{proof}
Starting with a nonzero minor found by elimination, the row/column replacement neighborhood of Lemma~\ref{lem:fixedminor} has polynomial size. It thus supplies the claimed certificate, with no symbolic expansion into exponentially many minors. For zero divisors the zero conclusion can instead be certified by the rank tests used above.

\begin{remark}
Neither theorem is a hill-climbing claim for the absolute value of determinants. Even if every prime has a minimizing state, those states need not be the same. In the complexity argument only the positive integer gcd must decrease at each strict round. No effective polynomial-time optimization is asserted for general valuation domains or arbitrary finite groups.
\end{remark}

\section{Valuation domains and ideal-theoretic extensions}\label{sec:valdomain}

The integer and PID formulas above are not restricted to discrete valuations. We make the extension precise because it gives an ideal-closure result over general domains. A finite matrix over a valuation domain can be diagonalized by minimum-valuation pivots as in Lemma~\ref{lem:fixedminor}; this gives Smith form, including primitive bases and free complements for saturated finite-dimensional rational row and column spaces.

\begin{theorem}\label{thm:valuationpencil}
The square formula of Theorem~\ref{thm:square}, the weighted frontier, and the Balanced Pencil Principle hold over every valuation domain (gcds are generators of finitely generated ideals). For a Pr\"ufer domain \(R\) the coefficient ideal of the balanced pencil equals the ideal of actual permutation minors. Over an arbitrary integral domain, these two ideals have equal integral closures.
\end{theorem}
\begin{proof}
We detail the nondiscrete square step. Saturate the input factors as above and assume they are primitive. Write \(a_0=\nu(u)\), \(b_0=\nu(v)\) and \(\eta=\ell ABq\) using the definitions of Theorem~\ref{thm:square} with generators in the valuation ring. Exact vanishing when \(u\) or \(v\) is zero follows from the fixed annihilator; otherwise the maximum-rank result over the fraction field ensures a nonzero orbit determinant. Let its minimum valuation be \(\gamma\). If \(\gamma>0\), choose a determinant of minimum value and write \(J\) for its principal ideal. The rank-increasing field swap result over the residue field gives a contraction of rank at least \(r-1\) there, and necessarily rank \(r-1\) by \(\gamma>0\). Reduce with a unit \((r-1)\)-pivot. Its primitive null row and column modulo \(J\) give the products of differences in the swap determinant formula in Sections~3--4: every such product belongs to \(J\). Write \(\alpha_i=\ell'a_i\) and \(\beta_i=b_iw\) for the primitive null row \(\ell'\) and null column \(w\), as in Proposition~\ref{prop:necessary}. Let \(c,e\) be the minima of the valuations of their respective differences, each truncated at \(\gamma\) (with empty or identically zero difference lists having minimum \(+\infty\) before truncation). Both \(c,e\) are nonnegative values realized by nonzero elements of \(R\): each is either the value of an actual difference or \(\gamma\), realized by a minimizing determinant. In particular, if \(\nu(d_c)=c\) then \(\{x\in R:\nu(x)\ge c\}=(d_c)\), and likewise for \(e\). If \(c+e<\gamma\), both minima are attained by nonzero differences. Choose indices with \(\nu(\alpha_{i_1}-\alpha_{i_0})=c\) and \(\nu(\beta_{j_1}-\beta_{j_0})=e\). The lists
\[
 \frac{\alpha_i-\alpha_{i_0}}{\alpha_{i_1}-\alpha_{i_0}},
 \qquad
 \frac{\beta_i-\beta_{j_0}}{\beta_{j_1}-\beta_{j_0}}
\]
lie in \(R\) by minimality and each has distinct residue values at the two chosen indices (zero and one). Lemma~\ref{lem:partition} yields a pair separated in both residue partitions. The corresponding product of differences has valuation \(c+e<\gamma\), contradicting its membership in \(J\). Thus \(c+e\ge\gamma\). If \(c>0\), the primitive null row has a common coordinate value on all the columns modulo \((d_c)\); this value is a unit since otherwise reduction modulo the maximal ideal would give a nonzero left annihilator of the primitive factor \(A\). Rescaling gives the all-ones row in the row lattice of \(A\) modulo \((d_c)\). Also \(\ell'M=\sum_i\alpha_i b_i\equiv0\pmod J\), and \(J\subseteq(d_c)\) since \(\gamma\ge c\). Thus the unit common value forces \(\sum_i b_i\in(d_c)\). By the definitions of the ones-class and sum contents, \(c\le\min(\nu(\delta_A),\nu(s_B))=a_0\). Similarly \(e\le b_0\); when a minimum is zero the corresponding inequality is automatic. This proves \(\gamma\le a_0+b_0\).

The lower bound uses the row and column congruences modulo the principal ideals \((u)\),\((v)\), giving the overlap congruence modulo \((uv)\) in the balanced-pencil proof. It yields \(\gamma\ge\min(a_0+b_0,\nu(\eta))\) even coefficientwise. If \(\nu(\eta)<a_0+b_0\) and both depths are positive, the unit complementary minor at the residue-rank \(r-1\) contraction gives exactly \(\nu(\eta)\), by expansion along the common row and column. If either depth is zero, the corresponding congruence makes \(\nu(\eta)\ge a_0+b_0\). Together these prove the square formula; if \(\gamma=0\), the lower bound already suffices. The arguments use only comparison and addition in an ordered value group and principal ideals, not discrete steps. The frontier proof uses divisibility and coefficient bilinearity, so it remains exact. For the pencil, the same lower bound holds for every coefficient and evaluation at permutations gives the reverse containment.

Denote the two finitely generated ideals by \(J_k,H_k\). Localization commutes with the finite coefficient and minor ideals. Every maximal localization of a Pr\"ufer domain is a valuation domain, so local equality gives \(J_k=H_k\). In an arbitrary domain, every valuation overring in its fraction field gives equal extended ideals. The valuative criterion for integral closure of ideals \cite[Theorem 6.8.3]{swansonhuneke} then gives \(\overline{J_k}=\overline{H_k}\), without asserting equality of the original ideals.
\end{proof}

\section{Two elementary applications}\label{sec:applications}

For integer vectors \(a,b\), write \(\Delta(a)=\gcd_{i,j}(a_i-a_j)\). At order one the Balanced Pencil Principle immediately yields
\[
 \gcd_P(a^tPb)=\gcd(a^tb,\Delta(a)\Delta(b)).
\]
Indeed its linear coefficients in \eqref{eq:pencil} are \((a_i-a_N)(b_j-b_N)\) in addition to the unpermuted dot product. This elementary rearrangement identity can also be proved directly with transpositions; we include it as an illustration rather than a priority claim.

\begin{proposition}[Balanced intersection determinants]\label{prop:partition}
Let \(A\in\Z^{k\times N}, B\in\Z^{N\times k}\), with the ones row in the integral row lattice of \(A\) and the ones column in the integral column lattice of \(B\). Use integral unimodular output changes to write \(A=[\one^t;A']\), \(B=[\one,B']\), set \(a=A'\one\), \(b=\one^tB'\) and \(U=[e_i-e_N]_{i<N}\). Then
\[
  \gcd(N,\cont(a)\cont(b))\mid G_{S_N,k}.
\]
If \(A'U\), \(U^tB'\) have primitive maximal rank \(k-1\), equality holds. At \(k=1\) use the convention that the empty vectors have content zero.
In particular, for two partitions of an \(N\)-element set into \(k\) nonempty parts of sizes \(s_i,t_i\), the gcd of the determinants of their intersection matrices over all relabelings is
\[
 \boxed{\gcd\bigl(N,(\gcd_i s_i)(\gcd_j t_j)\bigr).}
\]
\end{proposition}
\begin{proof}
The coefficient vectors representing ones are primitive, hence extend to unimodular bases even if a matrix has deficient rank. The case \(k=1\) reduces to \(A=\one^t,B=\one\). For \(k\ge2\), use the balanced pencil \(C=\lambda I+UYU^t\), put \(M=A'B'\) and \(Z=A'UYU^tB'\). Block determinant expansion gives
\[
 \det(ACB)=\lambda N\det(\lambda M+Z)
             -\lambda^2 b\,\adj(\lambda M+Z)a.
\]
The displayed gcd divides every coefficient and hence every actual determinant. Under the primitivity assumptions, unimodular row and column changes and an invertible integral linear substitution in \(Y\) make \(Z\) an independent generic square block. The term of \(\lambda\)-degree one has content \(N\). Modulo \(N\) the term of \(\lambda\)-degree two is \(-b\adj(Z)a\). Distinct cofactors have disjoint monomial supports, since a monomial identifies its omitted row and column; each has content one. (For \(k=2\) this term is simply \(-b_1 a_1\).) Its coefficient ideal modulo \(N\) is thus generated by \(b_i a_j\). The full content divides both \(N\) and their gcd, since the \(N\)-multiple terms do not affect that gcd. Apply Theorem~\ref{thm:pencil}.

For two partitions, take their indicator matrices, sum one set of rows or columns to get the corresponding ones vector, and keep the other \(k-1\) parts; choose the removed anchor coordinate from the omitted part in each difference proof. This gives identity minors for the two difference matrices (the sum-zero basis can be changed independently). Omitting a part leaves the gcd of its sizes together with \(N\) unchanged. Adding the omitted part to either size list changes the pairwise-product ideal modulo \(N\) by nothing, since the omitted size is \(N\) minus the sum of the remaining sizes. The formula follows.
\end{proof}

For equal block sizes \(s_i=t_i=d=N/k\), this is \(d\gcd(d,k)\). For example, with three parts of size two the gcd is two, attained by the intersection matrix with rows \((1,1,0),(0,1,1),(1,0,1)\). The formula shows that even when the determinant gcd is one, existence of a single unimodular intersection matrix is a more restrictive problem.

The field-rank theorem also gives the familiar linear-complementary-equidual code criterion. For a generator matrix \(G\) of a code \(C\), existence of an invertible \(GPG^t\) is equivalent to \(\one\notin C\cap C^\perp\). This is the conjecture of Nikseresht, Namazi and Beygi Khormaei \cite{lced}, already established over every field by Liu \cite{liu} before Version~1 of this work. It is not a new solution here. More generally the minimum relative hull dimension of two permuted codes is the dimension of the first code minus the maximum rank of the contraction of their generator matrices; the field-rank criterion simply determines that rank. The new arithmetic conclusions concern higher coefficient and prime-power divisibility, not a new coding-theory priority claim.

\section{An extension to irreducible Weyl groups}\label{sec:weyl}

The compression method requires enough roots to polarize a quadratic form integrally. It is not a property of all reflection groups.

\begin{theorem}[One-reflection parity principle]\label{thm:weyl}
Let \(\Phi\) be an irreducible finite crystallographic root system, \(W\) its Weyl group, and \(R\) a valuation domain with fraction field \(K\). Normalize the integral form \(b\) on its root lattice so \(d_\alpha=b(\alpha,\alpha)/2\) is one for short roots and two or three for long roots (one for all simply-laced roots). Suppose that all \(d_\alpha\) are units of \(R\). Act on the root lattice after base change to \(K\), optionally adjoining any trivial summand. Sign means the abstract determinant character of the real root representation, regardless of the specialized characteristic. For arbitrary compatible matrices and each minor order \(k\), if a negative-sign \(w_0\) attains the full-group minimum \(g_{W,k}<\infty\), the minimum over \(W^+=\ker(\mathrm{sign})\) equals
\[
  \min_{\alpha\in\Phi}d_k(t_\alpha w_0).
\]
A positive-sign full-group minimizer already attains the restricted minimum. This includes types \(A,D,E\) at every prime and the remaining irreducible types away from their lacing prime.
\end{theorem}
\begin{proof}
It suffices by Lemma~\ref{lem:gaussproject} to prove square output. Write \(M=Aw_0B\), \(L=w_0BM^{-1}A\) and \(Q(\alpha)=b(\alpha,L\alpha)\), with the root functional extended by zero on the trivial summand. Minimality makes all group ratios integral. The formula
\[
 t_\alpha=I-\alpha b(\alpha,\cdot)/d_\alpha
\]
gives the reflection ratio \(1-Q(\alpha)/d_\alpha\), so \(Q(\alpha)\in R\). Take an integral simple-root basis \(\alpha_i\) and set \(X_{ij}=b(\alpha_i,L\alpha_j)\). For distinct simple roots, their unique path in the connected Dynkin diagram has no chords. A sum of any contiguous nonempty subpath is a root, by the root-string property: the next simple root has strictly negative Cartan pairing with the preceding sum since it is connected only to its last vertex. For \(S\) the full path sum,
\[
 Q(S)-Q(S-\alpha_i)-Q(S-\alpha_j)+Q(S-\alpha_i-\alpha_j)=X_{ij}+X_{ji}.
\]
All arguments on the left are roots or zero. Hence the symmetric sums and diagonals of \(X\) are integral. The two-simple-reflection ratio is
\[
 \frac{\det\begin{pmatrix}
 d_i-X_{ii}&b(\alpha_i,\alpha_j)-X_{ij}\\
 -X_{ji}&d_j-X_{jj}
 \end{pmatrix}}{d_i d_j}.
\]
Its integrality and the unit hypothesis imply \(X_{ij},X_{ji}\in R\) by the same negative-valuation argument as Lemma~\ref{lem:compress}. Thus the ordered compression on every list of roots is integral.

Let \(\delta\) be the smallest valuation of a single-reflection ratio. If \(\delta=0\), the assertion is immediate. Otherwise take \(J\) generated by a minimizing ratio, or \(J=0\) if \(\delta=\infty\). All \(Q(\alpha)\equiv d_\alpha\pmod J\). The reference integral quadratic on the root lattice is \(q_0(\sum_i x_i\alpha_i)=\sum_i d_i x_i^2+\sum_{i<j}b(\alpha_i,\alpha_j)x_ix_j\). Using the same path polarization, \(Q\equiv q_0\pmod J\) everywhere on the root lattice. For a word of reflections in roots \(\beta_1,\ldots,\beta_d\), set \(U=[\beta_i]\), let \(V^t\) have rows \(b(\beta_i,\cdot)/d_{\beta_i}\), and let \(T\) be unit upper triangular with \(T_{ij}=b(\beta_i,\beta_j)/d_{\beta_i}\) for \(i<j\). Put \(D=\operatorname{diag}(d_{\beta_i})\). Induction as in Lemma~\ref{lem:word} gives the word matrix \(I-UT^{-1}V^t\). Its determinant ratio is
\[
  \det(T-V^tLU)=\frac{\det(DT-DV^tLU)}{\det D}.
\]
The matrix in the numerator is integral and strictly alternating modulo \(J\): its diagonal follows from \(Q\equiv q_0\) and its opposite entries sum to zero by the polarization identity. For a negative-sign word the length is odd, so its numerator belongs to \(J\). Because \(\det D\) is a unit the ratio belongs to \(J\). Every positive-sign element is such a word times \(w_0\), and one reflection realizes the minimum of the ratios. This proves the theorem.
\end{proof}

\begin{example}[Failure for reducible root systems]
Take the six-coordinate sign-change group of type \(A_1^6\) over \(\FF_{11}\). Let \(C\) be the symmetric conference matrix indexed by \(\infty,0,1,2,3,4\), with zero diagonal, entries one involving \(\infty\), and entries \(\chi(i-j)\) for distinct finite indices, where \(\chi\) is the quadratic character modulo five. Direct multiplication gives \(C^2=5I\). Hence \(S=C/4\) satisfies \(S^2=I\) in \(\FF_{11}\). The idempotent \(L=(I+S)/2\) has rank three, since its trace is three and its rank is between zero and six. Factor \(L=B_0A_0\) with \(A_0B_0=I_3\), using a basis of its image and coordinate left inverse. Absorb a fixed negative-sign element into \(B_0\) and take that element as \(w_0\); then the reference contraction is the identity. Every single-coordinate reflection has ratio \(1-2L_{ii}=0\), but the three-coordinate reflection on \(\{\infty,0,1\}\) has ratio \(\det(-S_{\{\infty,0,1\},\{\infty,0,1\}})=-2/4^3\ne0\). Thus an even full-rank contraction exists but all single-reflection even neighbors of this full-rank odd contraction are singular. Integer lifts, with the 11-adic valuation, give the analogous strict valuation counterexample. No bad-lacing extension or polynomial-time full-group optimization theorem is asserted.
\end{example}

\section{Where even-permutation divisors can differ}\label{sec:depth}

The one-transposition formula computes the individual divisor even when group restriction does change it. We record exact restrictions on the degrees where this can happen, and sharp adjacent-order bounds. This concerns actual determinant pairings, not the full integral span of compound matrices.

\begin{theorem}[Off-center rigidity and sharp adjacent bounds]\label{thm:offcentre}
Let \(A,B\) be integer matrices of compatible sizes; put \(G_S=G_{S_N,k}\), \(G_A=G_{A_N,k}\). If \(G_S=0\), then \(G_A=0\).
\begin{enumerate}
\item If \(\min(k,N-k)<(N-2)/2\), then \(G_A=G_S\).
\item If \(N=2h\ge4\) and \(k=h\pm1\), then for every prime \(p\) and \(G_S>0\),
\[
 0\le \nu_p(G_A)-\nu_p(G_S)\le
 \begin{cases}
 \nu_p(N)&p\text{ odd},\ p\mid N,\ (-1)^h\text{ square in }\FF_p,\\
 \nu_2(N)-1&p=2,\ 8\mid N,\\
 0&\text{otherwise.}
 \end{cases}
\]
Each positive bound is attained by an actual pair of integral square-output matrices at that prime; bounds at different primes are not claimed simultaneously.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof of the upper bounds]
First consider square output and \(G_S>0\). A strict excess \(\ell>0\) at \(p\) forces an odd symmetric minimizer with invertible \(M=AP_0B\). Use \(L=P_0BM^{-1}A\) of rank \(k\) over \(\Q_p\). By the single-swap congruences, the quadratic \(Q(z)=z^tLz\) on the sum-zero lattice in the difference basis is congruent mod \(p^\ell\) to \(q_0(z)=\sum z_i^2+\sum_{i<j}z_iz_j\). If the excess is infinite the congruence holds at all finite powers. The polar matrix \(S=F^t(L+L^t)F\) has rank at most \(2k\) and
\begin{equation}\label{eq:polar}
 S\equiv I_{N-1}+\mathbf 1\mathbf 1^t\pmod {p^\ell}.
\end{equation}
The latter Gram matrix has rank \(N-1\) if \(p\nmid N\) and \(N-2\) otherwise. Thus strict loss forces \(2k\ge N-2\) and \(2k\ge N-1\) at the good primes.

The standard signed coordinate-complement Hodge map sends decomposable exterior coefficients of order \(k\) to those of order \(N-k\), preserving the pairing and intertwining the permutation action up to its sign. After extracting contents, primitive integral decomposable wedges are realized by bases of saturated lattices; their complementary wedges are also primitive. Hence this correspondence preserves the symmetric and alternating valuations up to the same constant factor, and the same bounds apply with \(k\) replaced by \(N-k\). This proves the first assertion and leaves only the even adjacent and central orders (the two central orders at odd length).

For \(N=2h,k=h-1\), strict loss requires \(p\mid N\). Since \(S\) has rank exactly \(N-2\), its determinant vanishes; taking determinants in \eqref{eq:polar} gives \(p^\ell\mid N\). At \(p=2\) choose a primitive vector \(z\) spanning the rational kernel of \(S\). Equation \eqref{eq:polar} implies all its difference coordinates are congruent to a common unit \(c\) modulo \(2^\ell\). In characteristic zero \(2Q(z)=z^t S z=0\), hence
\[
 0\equiv q_0(z)\equiv c^2 N(N-1)/2\pmod {2^\ell}.
\]
This gives \(\ell\le\nu_2(N)-1\), in particular \(4\mid N\) in the strict case.

There is a further necessary condition. Reduce the quadratic on the sum-zero lattice modulo \(p\). Its polar radical is the constant line, on which the quadratic is zero (at \(p=2\) because \(4\mid N\)). Quotienting gives a nonsingular quadratic space of dimension \(N-2=2(h-1)\). The rational space \(\ker L\cap\ker(\mathbf1^t)\) has dimension at least \(h\) and is singular for \(Q\). Its saturated lattice reduces to a singular subspace of the same dimension for \(q_0\). The quotient loses at most one dimension. Thus the quotient must be split. For odd \(p\), the determinant square class of its polar form is \(-1\): remove a hyperbolic plane containing the isotropic constant line from the ambient orthonormal space. A nondegenerate quadratic form over an odd finite field of dimension \(2(h-1)\) is split precisely when its determinant has square class \((-1)^{h-1}\), by classification of finite-field quadratic forms. This gives the stated odd-prime condition.

At \(p=2\), on the even-weight subspace in \(\FF_2^N\), the quadratic is \(\operatorname{wt}(z)/2\pmod2\) in ambient coordinates. The number of its zeros is \(2^{N-2}+2^{N/2-1}\cos(N\pi/4)\), by the fourth-root-of-unity filter on binomial coefficients. Divide by two for the constant-line quotient. A split \(2(h-1)\)-space has \(2^{N-3}+2^{N/2-2}\) zeros (count \(x\cdot y=0\) by \(x=0\) and \(x\ne0\)); the sign forces \(8\mid N\). Hodge duality proves the other adjacent bound. For rectangular matrices choose a row/column pair whose symmetric-minimum minor attains the collective minimum at the given prime. Its alternating valuation bounds the collective one from above, and subset inclusion gives the opposite inequality.
\end{proof}

\begin{proof}[Sharpness of the positive adjacent bounds]
Let \(r=h-1\) and \(a\) be the positive upper bound at an allowed prime. Work over \(R=\Z/p^a\Z\). The sum-zero submodule modulo the constant line is a free rank \(2r\) module \(H\) equipped with a quadratic form: \(q(x)=\tfrac12 x^t x\) at odd \(p\), and \(q(x)=\sum_{i<j}x_i x_j\) at two. In the latter case the polar pairing is minus the usual dot product on the sum-zero space. The constant line is a primitive direct summand, is polar-radical and has zero quadratic value since \(p^a\mid N\) at odd \(p\) and \(a=\nu_2(N)-1\) at two. The quotient polar matrix is invertible by its residue reduction. The residue form is split by the preceding criterion. In characteristic two, an explicit singular half-dimensional subspace before the quotient is the direct sum of length-eight binary codes generated by the four vectors
\[
 11111111,\quad11110000,\quad11001100,\quad10101010.
\]
These have doubly even weights and pairwise zero dot products; their span contains the constant line. A residue hyperbolic pair lifts to an integral hyperbolic pair: starting with lifts \(v,w\) with unit polar pairing, solve \(q(v+t w)=0\) with \(t\in pR\) one digit at a time using the unit derivative. Normalize the pairing to one and replace \(w\) by \(w-q(w)v\). The resulting nonsingular plane splits off, and induction gives a hyperbolic basis for \(H\). Denote its two complementary singular summands by \(E,D\), of rank \(r\).

We need the following exact fact over \(R\). If a totally singular direct summand \(Y\) of rank \(r\) has odd-dimensional residue intersection with \(E\), its polar pairing determinant with \(E\) is zero in \(R\). To see this, choose a hyperbolic basis \(e_i,f_i\) with \(E=\langle e_i\rangle\); changing basis in \(E\) and the inverse-transpose basis in its dual half arranges the residue intersection to be \(\langle e_1,\ldots,e_d\rangle\). The projection of \(\bar Y\) on the dual half is the annihilator of that intersection, so the remaining residue basis vectors are \(f_j+\sum_i a_{ij}e_i\), \(j>d\). Subtracting combinations of the first \(d\) basis vectors removes their first \(d\) coefficients. The remaining matrix is strictly alternating by total singularity; an alternating shear then removes it. These basis changes and strictly alternating shears lift over \(R\) and preserve \(E\). Now \(Y\) is the graph over \(X_0=\langle e_1,\ldots,e_d,f_{d+1},\ldots,f_r\rangle\) in its hyperbolic dual complement: projection is invertible modulo \(p\), hence invertible over \(R\). The graph matrix \(M\) is strictly alternating by total singularity. The pairing with \(E\) has block form
\[
 \begin{pmatrix}M_{[d],[d]}&*\\0&I\end{pmatrix},
\]
whose determinant vanishes since \(d\) is odd.

Every coordinate transposition acts on the residue quadratic space by a symmetry in a nonsingular root. For any two maximal singular subspaces \(E,Y\), such a reflection toggles the parity of \(\dim(E\cap Y)\). Here is a direct proof. A reflection in \(u\) replaces \(Y\) by \(t_uY\), and \(Z=Y\cap t_uY=Y\cap u^\perp\) has codimension one in both: since \(Y^\perp=Y\) and \(q(u)\ne0\), the polar pairing with \(u\) is nonzero on \(Y\). The quotient \(Z^\perp/Z\) is a hyperbolic plane with exactly two singular lines, \(Y/Z\) and \(t_uY/Z\) (distinct because their sum contains the nonsingular root). The image of \(E\cap Z^\perp\) in this plane is a singular line: its dimension is one by nondegeneracy and \(E^\perp=E\), since \(\dim(E\cap Z^\perp)=1+\dim(E\cap Z)\). It equals precisely one of the two lines, so precisely one intersection gains a dimension beyond \(E\cap Z\). This argument works in characteristic two as well.

Fix an odd transposition \(T\) and pair \(E\) with \(PTD\). The residue intersection is odd-dimensional for every even \(P\) by the toggling fact, so the actual determinant vanishes modulo \(p^a\). For \(P=T^{-1}\), the pairing is a unit. Lift bases from the quotient to the sum-zero module and then to integer rows and columns. The pairings in the original coordinates agree with the quotient polar pairing up to a unit sign. They give a genuine integral contraction, with symmetric minimum zero and alternating minimum at least \(a\). The proved upper bound gives equality. Hodge duality again handles the other adjacent degree.
\end{proof}

\begin{proposition}[Genuine central obstruction]\label{prop:central}
For every even \(N=2h\ge4\), order \(h\) admits genuine integer factors with nonzero symmetric divisor prime to five and alternating divisor divisible by five. For every odd \(N=2h+1\ge3\), both central orders \(h,h+1\) admit genuine integer examples of strict alternating fixed-divisor loss at some odd prime not dividing \(N\).
\end{proposition}
\begin{proof}
At even length work in the ambient orthonormal space over \(\FF_5\). The vectors \(e_{2i-1}+2e_{2i}\) and \(e_{2i-1}-2e_{2i}\), respectively, span two complementary totally isotropic halves \(E,D\) with nonsingular cross pairing. On their middle exterior wedges the Hodge operator is an isometry, maps each wedge line to its own line (both spaces equal their orthogonal complements), and intertwines permutation actions with sign. If the eigenvalues on the two nonzero wedges are \(\alpha,\beta\), the nonzero cross pairing implies \(\alpha\beta=1\). Twist the second wedge by an odd transposition \(T\). For every even \(P\) the Hodge eigenvalues in the pairing now multiply to \(-1\), forcing the pairing zero since characteristic is not two. At \(P=T^{-1}\) the cross pairing is nonsingular. Lifting the bases to integers proves the assertion.

At odd length write \(d=(-1)^h N\). Choose a positive even integer \(m\) with \(|dm^2-1|>1\) and any prime factor \(p\) of that odd number. Then \(p\nmid N\) and \(d\) is a square modulo \(p\). In the sum-zero hyperplane the nondegenerate dot-product form has determinant square class \(N\), hence is split by the finite-field classification. Choose complementary isotropic halves there. The permutation action on this hyperplane has determinant equal to the sign since the constant line is fixed and is an orthogonal complement. For the Hodge operator defined by any nonzero volume in this hyperplane, the induced pairing is preserved up to one common nonzero scalar; the nonzero unpermuted cross pairing shows that the product of the two eigenvalues equals that scalar. It cancels in the same sign argument, yielding a genuine central obstruction at order \(h\). Adjoining the constant vector to the rows and columns adds the fixed nonzero scalar block \(N\), giving the order \(h+1\).
\end{proof}

\begin{example}
For \(N=4,k=2\) take
\[
 A=\begin{pmatrix}1&2&0&0\\0&0&1&2\end{pmatrix},\qquad
 B=\begin{pmatrix}-2&0\\1&0\\0&1\\0&-2\end{pmatrix}.
\]
All twelve even determinants lie in \(\{-15,0,15\}\), whereas the twelve odd determinants lie in \(\{-9,-6,0,6,9\}\), and every listed value occurs. The two gcds are 15 and 3. Thus a universal exact replacement of \(S_N\) by \(A_N\) in the Balanced Pencil Principle is false at middle order, even though Theorem~\ref{thm:evenstar} gives an exact per-input algorithm.
\end{example}

\begin{corollary}[No parity rank loss over formally real fields]\label{cor:real}
For \(N\ge3\), the alternating and symmetric maximum contraction ranks are equal over every formally real field. In particular for integer matrices \(G_A\ne0\) whenever \(G_S\ne0\). The restriction \(N\ge3\) is necessary.
\end{corollary}
\begin{proof}
For square output and \(1\le k\le N-2\), suppose an invertible odd contraction has only singular single-swap neighbors. The root polarization then gives \(Q=q_0\) exactly on the sum-zero subspace. The latter is half the sum of squares in ambient coordinates, anisotropic over a formally real field, whereas \(\ker L\) meets the sum-zero subspace in positive dimension. This contradicts \(Q=q_0\). For degree \(N-1\), use Hodge complement and the degree-one result; endpoints are immediate. For general rectangular inputs apply the corresponding result to one nonzero original maximum-rank minor. At \(N=2\) take \(A=(1,0)\), \(B=(0,1)^t\).
\end{proof}

\section{Scope and reproducibility}
The square theorem and the local certificate give exact collective ideals, not the determinant of an optimal permutation in an absolute-value ordering. The generic balanced pencil has a collective Smith divisibility sequence, but a single permutation need not realize it. The alternating theorem is about actual original contraction minors; no claim of equality of full integral compound spans is used. At central degrees the alternating excess can differ and the one-transposition algorithm remains exact; detailed central local-order arithmetic is reserved for a separate treatment. The Weyl theorem is a reduction from the full-group minimum, not a polynomial algorithm for arbitrary Weyl groups or a bad-lacing theorem.

The reproducibility package includes the four baseline exact Version~1 checkers as well as independent controls for adjacent parity obstructions, local gcd descent, and one-transposition and reflection principles. Exact integer and finite-field methods, not floating-point determinants, are used. The baseline includes 90 arbitrary balanced-pencil profiles with 10,368 permutations and 42 symbolic pencils with 3,287 coefficients and 420 permutations. The one-transposition checker tests 57 profiles, 76,592 permutation-order cases, 176,075 odd minimizers, and 4,209,308 neighbor lookups, including zero and strictly positive excess cases. The new descent checker tests 59 profiles, 12,212 permutation-order cases, 16 strict global gcd descents and 274 original-minor descents. The reflection checker tests 44 type B/D profiles, 7,128 group elements, 13,195 odd minimizers, and 16 type G2 profiles with 2,220 reflection-neighbor tests; the reducible example is included. Additional exact local controls accompany the extended parity proofs. All fourteen packaged scripts completed a fresh replay. The reference local algorithm also independently checked 45 profiles and 224 actual original-minor certificate values by exhaustive small oracles; the computational path itself does not enumerate permutations or all minors. Some controls explore research directions not asserted in this paper; see the scope in the archive README. Computations corroborate the unrestricted proofs, not replace them. The primary local and parity arguments have been internally scrutinized by independent AI agents; this is not human peer review or formal kernel verification.

\section*{Disclosure}
The problem selection, direction and publication decisions are human-led. Substantial AI assistance contributed to exploration, proof derivation, writing, literature investigation, implementation and internal checking. No independent human peer review or formal verification of this manuscript is claimed. The cited classical and credit-bearing field results are not presented as newly discovered here. Version~2 preserves the public Version~1 record while extending its mathematics.


\begin{thebibliography}{99}

\bibitem{bareiss}
E. H. Bareiss,
Sylvester's identity and multistep integer-preserving Gaussian elimination,
\emph{Math. Comp.} \textbf{22} (1968), 565--578.
\href{https://doi.org/10.1090/S0025-5718-1968-0226829-0}{doi:10.1090/S0025-5718-1968-0226829-0}.

\bibitem{kb}
R. Kannan and A. Bachem,
Polynomial algorithms for computing the Smith and Hermite normal forms of an integer matrix,
\emph{SIAM J. Comput.} \textbf{8} (1979), 499--507.
\href{https://doi.org/10.1137/0208040}{doi:10.1137/0208040}.

\bibitem{peel}
M. H. Peel, Hook representations of the symmetric groups,
\emph{Glasgow Math. J.} \textbf{12} (1971), 136--149.
\href{https://doi.org/10.1017/S0017089500001245}{doi:10.1017/S0017089500001245}.

\bibitem{smith}
H. J. S. Smith,
On systems of linear indeterminate equations and congruences,
\emph{Phil. Trans. Roy. Soc. London} \textbf{151} (1861), 293--326.
\href{https://doi.org/10.1098/rstl.1861.0016}{doi:10.1098/rstl.1861.0016}.

\bibitem{zhan}
X. Zhan, Completion of a partial integral matrix to a unimodular matrix,
\emph{Linear Algebra Appl.} \textbf{414} (2006), 373--377.
\href{https://doi.org/10.1016/j.laa.2005.10.013}{doi:10.1016/j.laa.2005.10.013}.


\bibitem{lced}
A. Nikseresht, S. Namazi and M. Beygi Khormaei,
Linear Complementary Equi-Dual Codes, preprint, 2024,
\href{https://arxiv.org/abs/2408.05509}{arXiv:2408.05509}, Conjecture 1.

\bibitem{liu}
Y. Liu (responsible person; no human author claimed), Linear complementary equi-dual codes and coordinate transpositions,
Version 2, 27 December 2026,
\href{https://hexagonmath.org/2612.09215v1}{Hexagon 2612.09215v1};
\href{https://doi.org/10.5281/zenodo.25683003}{Zenodo concept DOI 10.5281/zenodo.25683003}.
Public Lean declarations in \href{https://github.com/wray-lee/oeis-conjectures-lean/tree/8079fe9fcab1cd717f32c2595b52a61b6cf7d531/lced-codes}{snapshot 8079fe9}.

\bibitem{wy}
C. Bischof and C. Van Loan, The WY representation for products of Householder matrices,
\emph{SIAM J. Sci. Statist. Comput.} \textbf{8} (1987), s2--s13.
\href{https://doi.org/10.1137/0908009}{doi:10.1137/0908009}.

\bibitem{compactwy}
R. Schreiber and C. Van Loan, A storage-efficient WY representation for products of Householder transformations,
\emph{SIAM J. Sci. Statist. Comput.} \textbf{10} (1989), 53--57.
\href{https://doi.org/10.1137/0910005}{doi:10.1137/0910005}.

\bibitem{swansonhuneke}
I. Swanson and C. Huneke, \emph{Integral Closure of Ideals, Rings, and Modules},
London Mathematical Society Lecture Note Series 336, Cambridge University Press, 2006.
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{Open author copy}.

\bibitem{vone}
S. Jeddi, Determinantal Divisors of Permutation Contractions, Version 1, 2026.
\href{https://doi.org/10.5281/zenodo.25833702}{doi:10.5281/zenodo.25833702}.

\bibitem{principia}
Principia Math In Progress, Singular translates of permutation matrices over arbitrary fields,
27 September 2026, MathDB 364319, manuscript.
\href{https://github.com/PrincipiaMathOrg/math-solutions/blob/a1b33719/site-backup/mathdb-364319/mathdb-364319-solution.tex}{Pinned source a1b33719}.

\bibitem{murota}
K. Murota, Finding optimal minors of valuated bimatroids,
\emph{Appl. Math. Lett.} \textbf{8} (1995), 37--41.
\href{https://doi.org/10.1016/0893-9659(95)00043-P}{doi:10.1016/0893-9659(95)00043-P}.

\end{thebibliography}
\end{document}